\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Hyperbolic 3-manifolds with convex boundary are determined by the metric on their boundary},pdfauthor={Tejasvi Singh Tomar}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\CC}{\mathcal{CC}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\U}{\mathcal{U}}
\newcommand{\Lie}{\mathcal{L}}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\Isom}{\mathrm{Isom}}
\newcommand{\Diff}{\mathrm{Diff}}
\newcommand{\Hom}{\mathrm{Hom}}
\newcommand{\Mb}{\overline{M}}
\newcommand{\Eb}{\overline{E}}
\newcommand{\Nt}{\widetilde{N}}
\newcommand{\eps}{\varepsilon}
\newcommand{\so}{\mathfrak{so}}
\newcommand{\zz}{\mathfrak{z}}
\newcommand{\hh}{\mathfrak{h}}
\newcommand{\II}{\mathrm{I\!I}}
\newcommand{\nn}{\mathsf n}
\newcommand{\m}{\mathbf m}
\newcommand{\sg}{\sigma}

\newcommand{\das}{da_{\sigma}}
\newcommand{\Bs}{B^{\sigma}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\dvg}{div}
\DeclareMathOperator{\area}{area}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\im}{im}

\DeclareMathOperator{\sym}{sym}
\title[Hyperbolic 3-manifolds with convex boundary]{Hyperbolic 3-manifolds with convex boundary are determined by the metric on their boundary}
\author{Tejasvi Singh Tomar}
\date{}
\subjclass[2020]{Primary 57K32; Secondary 53C24, 53C45, 52A15, 30F40}
\keywords{hyperbolic 3-manifolds, convex boundary, rigidity, isometric embedding, Weyl problem, convex surfaces, Alexandrov surfaces, convex core}
\numberwithin{equation}{section}
\begin{document}
\begin{abstract}
We prove that a homeomorphism between compact hyperbolic 3-manifolds with convex boundary is homotopic, and in the orientable case isotopic, to an isometry if its restriction to the boundary is isotopic to an isometry of the path metrics. No regularity of the boundary is assumed. The statement was conjectured by Prosanov and was previously known for smooth strictly convex boundary, for balls, for Fuchsian manifolds, for convex cores (Dular and Schlenker) and, for most topological types, for a dense class of hyperbolic boundary metrics with cone points. The proof extends an energy identity of Dular and Schlenker to general variations of the boundary metric. Along a path of smooth strictly convex domains the energy is bounded by the variation of the boundary metric, integrated against the mean curvature. We join smooth approximations of two manifolds with the same boundary metric by a path on which this quantity is controlled. Flat parts are avoided by first scaling the metric. We also prove existence and uniqueness for smooth metrics of curvature greater than $-1$, including balls and solid tori; the ordinary implicit function theorem, applied to the shape operator, gives the deformation step.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}

\subsection{The conjecture}\label{sec:conj}
By a \emph{compact hyperbolic $3$-manifold with convex boundary} we mean a compact connected $3$-manifold $N$ with non-empty boundary and with a metric that is locally isometric to a subset of $\HH^3$ which is convex, closed and has interior points. No regularity of $\partial N$ is assumed. The boundary carries the path metric that is induced by the lengths of curves in $\partial N$, and this metric has curvature at least $-1$ in the sense of Alexandrov. The following conjecture was formulated by Prosanov~\cite[Conj.~1.2.4]{Pro23}.
\begin{quote}
\emph{Let $M^1$ and $M^2$ be compact hyperbolic $3$-manifolds with convex boundaries and $f\colon M^1\to M^2$ be a homeomorphism such that its restriction to the boundary is isotopic to an isometry. Then $f$ is isotopic to an isometry.}
\end{quote}
We prove it for all orientable manifolds and for solid Klein bottles. For the other non-orientable manifolds we prove that $f$ is homotopic to an isometry.

\begin{theorem}\label{thm:main}
Let $N^1$ and $N^2$ be compact hyperbolic $3$-manifolds with convex boundary, and let $f\colon N^1\to N^2$ be a homeomorphism whose restriction to the boundary is isotopic to an isometry $\iota\colon\partial N^1\to\partial N^2$ of the path metrics. Then there is an isometry $F\colon N^1\to N^2$ that extends $\iota$ and is homotopic to $f$. If $N^1$ is orientable or a solid Klein bottle, then $F$ is isotopic to $f$.
\end{theorem}

The boundary may be compressible, and balls, solid tori and Fuchsian manifolds are included. For orientable handlebodies, in particular for balls and solid tori, and for solid Klein bottles the step from a homotopy to an isotopy is elementary. For the other orientable manifolds it is a quoted theorem on Haken manifolds; see Lemma~\ref{lem:isotopy} and Remark~\ref{rem:hatcher}. For closed manifolds the theorem of Mostow says that every homeomorphism between hyperbolic $3$-manifolds is homotopic to an isometry.

If the boundary is smooth and strictly convex, its metric has curvature $K>-1$. For such metrics the following theorem is known; see Section~\ref{sec:history}. We give a proof in Section~\ref{sec:smooth}, since we need it for all topological types and with smooth dependence on the metric.

\begin{theorem}\label{thm:smooth}
Let $\Mb$ be a compact connected orientable $3$-manifold with non-empty boundary whose interior carries a complete convex co-compact hyperbolic metric. Every smooth metric $h$ with curvature $K>-1$ on $\partial\Mb$ is the boundary metric of a hyperbolic metric on $\Mb$ with smooth strictly convex boundary. This hyperbolic metric is unique up to isometries that are the identity on $\partial\Mb$ and isotopic to the identity, and it can be chosen to depend smoothly on $h$ along smooth paths of metrics.
\end{theorem}

A precise version, with the topologies of the spaces involved, is Theorem~\ref{thm:F}.

\subsection{Consequences}\label{sec:consequences}
The first corollary is the case in which $N^1$ and $N^2$ are balls. It is a theorem of Milka~\cite{Mil80}, based on the methods of Pogorelov; see Section~\ref{sec:history}.
\begin{corollary}\label{cor:ball}
Let $K_1,K_2\subset\HH^3$ be compact convex sets with interior points. Every isometry $\partial K_1\to\partial K_2$ of the path metrics is the restriction of an isometry of $\HH^3$.
\end{corollary}

Let $M$ be a manifold with a complete convex co-compact hyperbolic metric $g$. If the convex core $C(g)$ has interior points, it is a compact hyperbolic manifold with convex boundary, and its boundary metric is hyperbolic by a result of Thurston. The next corollary was proved before by Dular and Schlenker~\cite{DS26}, also for cores without interior points.
\begin{corollary}\label{cor:core}
Let $g_1$ and $g_2$ be complete convex co-compact hyperbolic metrics on $M_1$ and $M_2$ whose convex cores have interior points, and let $f\colon C(g_1)\to C(g_2)$ be a homeomorphism whose restriction to the boundary is isotopic to an isometry. Then $f$ is homotopic to the restriction of an isometry $M_1\to M_2$, and isotopic to it if $M_1$ is orientable.
\end{corollary}

Theorem~\ref{thm:main} applies in particular to polyhedral boundary, and more generally to boundary metrics that are hyperbolic with cone points of angle smaller than $2\pi$. In the last case Prosanov~\cite{Pro22} proved uniqueness for an open and dense set of metrics if $N$ is orientable and neither a ball nor a solid torus.
\begin{corollary}\label{cor:exist}
Let $\Mb$ be a compact connected $3$-manifold with non-empty boundary, and let $h$ be a metric of curvature at least $-1$ on $\partial\Mb$ in the sense of Alexandrov. Up to isometries that are the identity on $\partial\Mb$ and homotopic to the identity relative to $\partial\Mb$ there is at most one hyperbolic metric on $\Mb$ with convex boundary whose boundary metric is $h$.
\end{corollary}
The existence of such hyperbolic metrics was proved by Alexandrov if $\Mb$ is a ball, see~\cite[Sec.~VII.1 and~XII.2]{Ale06}, by Slutskiy~\cite[Thm.~1.6]{Slutskiy18} if $\Mb=S\times[-1,1]$ for a surface $S$ of genus at least two, by Prosanov~\cite[Theorem~A]{Pro22} for hyperbolic metrics with cone points of angle smaller than $2\pi$, and in~\cite[Thm.~8]{TomQ} for all metrics of curvature at least $-1$. In the last two results $\Mb$ is orientable, its interior is convex co-compact, and all boundary components have genus at least two. In all cases one has to exclude certain metrics for which the convex set degenerates to a surface or to a plane region.

\subsection{History}\label{sec:history}
\emph{Balls.} Uniqueness of closed convex surfaces in $\R^3$ with a given metric, without assumptions on the regularity, is a theorem of Pogorelov, see~\cite{Pog73}. For hyperbolic space the proof was completed by Milka~\cite{Mil80}; Prosanov~\cite{Pro23} states that a proof was outlined by Pogorelov and finalized by Milka. Milka's proof compares the positions of the two surfaces and uses Pogorelov's transformation of pairs of isometric surfaces and local results of Pogorelov in $\R^3$. For the smooth case in space forms there is a proof by integral formulas due to Guan and Shen~\cite{GS13}. In $\R^3$ Volkov~\cite{Vol68} estimated the change of a closed convex surface in terms of the change of its metric, by means of the total mean curvature of polyhedra, and stated that this gives a new proof of the uniqueness; see the discussion in~\cite[Appendix~A]{Pro23}. The strategy to obtain uniqueness from approximation and an estimate that survives the limit goes back to this work.

\emph{Smooth boundary.} For smooth metrics of curvature $K>-1$ and manifolds other than balls and solid tori existence was proved by Labourie~\cite{Lab92}. Schlenker~\cite[Thm.~0.1]{Sch06} proved existence and uniqueness, solid tori included; for balls the result is due to Alexandrov and Pogorelov.

\emph{General boundary.} Prosanov~\cite[Theorem~A]{Pro23} proved Theorem~\ref{thm:main} for Fuchsian manifolds, that is, for $S\times[0,1]$ with one totally geodesic boundary component, where $S$ is a closed orientable surface of genus at least two. In that proof, which develops the ideas of Volkov, the manifold with the given boundary metric is compared with cone-manifolds with the same boundary metric. It is an extremum of a discrete Hilbert--Einstein functional, and this principle is made quantitative and extended to general metrics by approximation. In~\cite{Pro22} Prosanov treated boundary metrics that are hyperbolic with cone points, for orientable manifolds other than balls and solid tori. The existence and the uniqueness result mentioned above are proved there. Izmestiev~\cite[Problems~4 and~5]{Izm11} proposed to study the infinitesimal rigidity of convex surfaces that are not smooth by variations of the Hilbert--Einstein functional.

\emph{Convex cores.} Dular and Schlenker~\cite{DS26} proved that a convex co-compact manifold is determined by the metric on the boundary of its convex core. Our proof is based on tools from their paper. They associate with a deformation of a hyperbolic manifold with convex boundary a non-negative energy, and for traceless and divergence-free variations of the boundary metric they express it by the variation of the shape operator~\cite[(30)]{DS26}. They also prove a compactness lemma by which this energy controls the change of the hyperbolic metric, and integrate a resulting lower bound for the Hessian of the dual volume along Weil--Petersson geodesics of boundary metrics of constant curvature, with constants that do not degenerate when the domains tend to the convex core. The theorem on convex cores is extended in~\cite[Thm.~1.1]{TomT} to geometrically finite manifolds, whose convex cores need not be compact.

\emph{Scaling.} The multiplication of a metric of curvature at least $-1$ by a factor larger than one is used by Slutskiy~\cite[Lemma~1.16]{Slutskiy18} to approximate it by smooth metrics of curvature larger than $-1$ in the proof of existence.

\subsection{Idea of the proof}\label{sec:idea}
Let $N_0$ and $N_1$ be two domains with the same boundary metric $h$. We approximate them by smooth strictly convex domains $N_0^j$ and $N_1^j$ in the same hyperbolic manifolds. The boundary metrics $h_0^j$ and $h_1^j$ converge to $h$, but only uniformly as distance functions. We join them by a path of smooth metrics of curvature larger than $-1$. By Theorem~\ref{thm:smooth} it is the path of boundary metrics of domains $N_t$, which begins with $N_0^j$ and ends with $N_1^j$. We have to show that $N_t$ moves very little.

The motion is measured by an energy $Q\ge0$. In Section~\ref{sec:identity} we prove for arbitrary variations $\dot h=h(s\cdot,\cdot)$ of the boundary metric an identity that contains the one of Dular and Schlenker. It shows that
\begin{equation}\label{eq:introQ}
Q=2\int_{\partial N}\tr(s\dot B)\,da+\int_{\partial N}\tr(s^2B)\,da
\end{equation}
if the traceless part of $s$ is divergence-free; the trace of $s$ is arbitrary. Here $B$ is the shape operator. We integrate over $t$ and remove $\dot B$ by an integration by parts in $t$. The result is
\begin{equation}\label{eq:introL}
\int Q\,dt\le C\Bigl(\max_t\int|s|H\,da+\int\!\!\int(|\dot s|+|s|^2)H\,da\,dt\Bigr),
\end{equation}
where $H=\tr B$ is the mean curvature. The measure $H\,da$ is the only trace of the second fundamental form. By an elementary estimate it gives at most the mass $4\pi\sinh2r$ to every ball of radius $r$ of the boundary metric, for every convex domain. This is sufficient to control the right side of~\eqref{eq:introL} along a suitable path, for which $s$ is not small everywhere: near a vertex the quotient of the two approximating metrics need not be close to one, and not even bounded, but its logarithm is controlled by logarithmic potentials, which are integrable with respect to $H\,da$.

The energy controls the change of the hyperbolic metric and, up to a deformation of the interior of $N$ that is small, the normal displacement $f$ of the boundary by the term $4\int Hf^2da$. If $\partial N$ contains totally geodesic pieces, there are normal displacements with $Q=0$. We therefore begin with a homothety. The metrics $h/(1-t)$, $0\le t\le T$, have curvature at least $-1+t$. The mean curvature is at least $2\sqrt t$ at the time $t$, and
\[
\int_{\partial N}|f|\,da\le C\,t^{-1/4}Q^{1/2} .
\]
The function $t^{-1/4}$ is square integrable, and by~\eqref{eq:introL} the integral of $Q$ is bounded. In the mean, that is, in $L^1$ of the boundary, the displacement is $O(T^{1/4})$, uniformly in $j$. Since the maps from $S$ to the boundaries are equicontinuous, it is then uniformly small for small $T$. For fixed $T$ we then join $h_0^j/(1-T)$ and $h_1^j/(1-T)$ by a path on which the right side of~\eqref{eq:introL} tends to zero for $j\to\infty$, and finally return to $h_1^j$ by scaling. We let first $j\to\infty$ and then $T\to0$.

For the proof of Theorem~\ref{thm:smooth} we use as in~\cite{Lab92} and in~\cite[Sec.~3]{TomW}, where manifolds with singular lines are treated, the shape operator $B$ as the unknown. It satisfies the elliptic system that consists of the Codazzi equation and the equation $\det B=K+1$. The linearization is onto if the genus is at least two. For spheres and tori it is not, but we show that the obstruction vanishes for all solutions of a slightly weaker system, and the usual implicit function theorem in H\"older spaces is sufficient. The infinitesimal rigidity follows from~\eqref{eq:introQ} for $s=0$. Uniqueness follows by a covering argument as in~\cite{Sch06}.

\subsection{What is new}\label{sec:new}
The energy, its positivity, the choice of the gauge and the identity~\eqref{eq:introQ} for traceless divergence-free $s$ are due to Dular and Schlenker~\cite{DS26}, as well as the idea to integrate such an estimate along paths of boundary metrics. What is new is the identity for general variations, in particular for conformal ones, the estimate~\eqref{eq:introL} in terms of the measure $H\,da$, its use for metrics of variable curvature and for limits that are not smooth, the use of the homothety for uniqueness, and the proof of Theorem~\ref{thm:smooth} without a theorem of Nash--Moser type and with a unified treatment of balls and solid tori. For $S\times\R$, with singular lines, the linear analysis and the use of the implicit function theorem are contained in~\cite[Secs.~3 and~4]{TomW}.

\subsection{Limits}\label{sec:limits}
Theorem~\ref{thm:main} is a statement on finite uniqueness; we prove no stability estimate. Infinitesimal rigidity is false in general, because totally geodesic pieces of the boundary have non-trivial normal infinitesimal deformations. The third fundamental form is not treated here; for dual metrics of curvature bounded below the corresponding theorem is proved in~\cite[Thm.~1.1]{TomX}.

The compactness of $N$ is necessary: the intersection of two half-spaces of $\HH^3$ is a wedge, and its boundary is isometric to $\HH^2$ for every value of the dihedral angle. In the proof compactness is used for the estimates in Section~\ref{sec:base} and for the bound of the area.

The sign of the curvature is used as well; in the sphere $\mathbb S^3$ the intersection of two hemispheres is a lens whose boundary is isometric to the round sphere $\mathbb S^2$, whatever the angle is. The proof fails for the following reason. For traceless divergence-free deformations $\dot g$ of a metric of constant curvature $\kappa$ the operator $(d^D)^*d^D$ is the multiplication by $\kappa$, and in the energy the term $|\dot g|^2$ appears with the factor $-\kappa$. For $\kappa=0$ the uniqueness of convex bodies is the theorem of Pogorelov, but the energy does not control $\dot g$, and scaling does not make the surfaces more curved, so that our proof does not apply.

\subsection{Organization}\label{sec:org}
Section~\ref{sec:setting} contains conventions, the reduction to marked domains in orientable manifolds, and a lemma on homeomorphisms that are the identity on the boundary. The energy identity and its consequences are proved in Section~\ref{sec:identity}, and Theorem~\ref{thm:smooth} in Section~\ref{sec:smooth}. Section~\ref{sec:base} contains uniform estimates for deformations of domains close to a given one. In Section~\ref{sec:potential} we collect estimates for conformal factors and show that the uniformizations converge. The path of metrics is constructed in Section~\ref{sec:path}, and the proof is completed in Section~\ref{sec:proof}.
\space
\section{Setting and reductions}\label{sec:setting}

\subsection{Conventions}\label{sec:conventions}
For a domain $N$ with smooth boundary in a hyperbolic $3$-manifold let $\nn$ be the exterior unit normal vector and $D$ the Levi-Civita connection of the manifold. The shape operator is $B\xi=D_\xi\nn$, so that convex domains have $B\ge0$, and $\II(\xi,\eta)=\langle B\xi,\eta\rangle$. We put $H=\tr B$ and
\[
P=H\id-B=\adj B .
\]
The induced metric has the curvature $K=\det B-1$, and we write $K_e=K+1=\det B$. The domain is \emph{strictly convex} if $B>0$. The area element is $da$. For a tangential field $\xi$ on $\partial N$ we write $\nabla\xi$ for the covariant derivative on $\partial N$. We identify symmetric bilinear forms with self-adjoint endomorphisms if the metric is clear. An endomorphism or a bilinear form is called TT if it is self-adjoint, traceless and divergence-free. On a surface with a metric $h$ the TT tensors are the endomorphisms $h^{-1}\varphi$, where $\varphi$ is the real part of a holomorphic quadratic differential for the conformal structure of $h$; we also call $\varphi$ a holomorphic quadratic differential. If $h_t$ is a smooth path of metrics on a surface, we write
\begin{equation}\label{eq:s}
\dot h=h(s\cdot,\cdot),\qquad s=h^{-1}\dot h,\qquad s=s_0+\tfrac12\tr(s)\id ,
\end{equation}
and a dot is the derivative with respect to $t$. The norms of endomorphisms are Hilbert--Schmidt norms. The Lie derivative is denoted by $\Lie$, and the Laplace operator $\Delta$ is the trace of the Hessian. For a smooth metric $h$ on a surface let
\begin{equation}\label{eq:nu}
\nu_h=(K+1)\,da .
\end{equation}
A metric of curvature at least $-1$ in the sense of Alexandrov on a closed surface has a curvature measure and an area measure, and $\nu_h$ denotes their sum, which is a non-negative measure~\cite[Thm.~2.0]{Mac98}. By $C$ we denote constants that may change from line to line. We say each time what they depend on.

\subsection{Convex co-compact manifolds}\label{sec:cc}
The following facts are standard.

\emph{Global convexity.} Let $N$ be a compact hyperbolic $3$-manifold with convex boundary. Its universal cover is isometric to a closed convex set $\Nt\subset\HH^3$ with interior points; see~\cite[Cor.~I.1.3.7 and Prop.~I.1.4.2]{CEG06} and~\cite[Sec.~2.1]{MRS20}. In fact $\Nt$ with its path metric is a complete locally convex space, shortest curves are geodesic segments of $\HH^3$, any two points are joined by such a segment, and it follows that the developing map is injective with convex image. Hence $N=\Nt/\Gamma$ is a domain in the complete manifold $E=\HH^3/\Gamma$. The group $\Gamma$ is discrete, because $\Nt$ has interior points, and torsion-free, because a finite group of isometries of $\Nt$ has a fixed point. It acts cocompactly on $\Nt$. So $E$ is convex co-compact, and $\Gamma$ is trivial, infinite cyclic and generated by a loxodromic element, or non-elementary. We call $\Gamma$ \emph{elementary} in the first two cases, in which $N$ is a ball, a solid torus or a solid Klein bottle.

\emph{Boundary at infinity.} For a torsion-free convex co-compact group $\Gamma$ with domain of discontinuity $\Omega$ let $E=\HH^3/\Gamma$ and $\Eb=(\HH^3\cup\Omega)/\Gamma$, which is a compact manifold with interior $E$. If $N\subset E$ is a compact domain that is convex, that is, the image of a closed convex $\Gamma$-invariant set $\Nt$ with interior points, then $\Eb\setminus\operatorname{int}N$ is homeomorphic to $\partial N\times[0,1]$. For smooth $\partial N$ the exterior normal rays give a diffeomorphism from $\partial N\times[0,\infty)$ onto $E\setminus\operatorname{int}N$, and in general the projection to $N$ of a parallel surface is a limit of homeomorphisms. This identifies $\partial N$ with $\partial\Eb$, uniquely up to isotopy.

\emph{Deformations.} Let $\Mb$ be a compact connected orientable $3$-manifold with non-empty boundary $S$ whose interior $M$ carries a convex co-compact hyperbolic metric. A \emph{marked structure} is a pair $(E,\varphi)$ of an oriented convex co-compact manifold $E$ and an orientation-preserving homeomorphism $\varphi\colon\Mb\to\Eb$. Two of them are equivalent if there is an isometry $a\colon E\to E'$ for which $a\circ\varphi$ is isotopic to $\varphi'$. Let $\CC$ be the set of equivalence classes. The holonomy defines a map from $\CC$ to the set $\Hom(\pi_1M,\Isom^+(\HH^3))/\mathrm{conj}$. The space of these structures was determined by Ahlfors, Bers, Kra, Marden, Maskit, Sullivan and Thurston; see~\cite[Thm.~11.1]{Can10} and~\cite{Mar74,Kap01}. There the markings are considered up to homotopy, and one obtains the quotient of the Teichm\"uller space of $S$ by the group of the isotopy classes of homeomorphisms of $\Mb$ that are homotopic to the identity, which acts freely. With markings up to isotopy, as here, one obtains the Teichm\"uller space of $S$ itself. We do not use this. We need the topology and the dependence on the holonomy explicitly, and we now describe them.

\emph{Nearby structures.} Let $(E_0,\varphi_0)$ be a marked structure with $E_0=\HH^3/\Gamma$, and let $\rho$ be a representation of $\Gamma$ close to the inclusion $\rho_0$. Let $N\subset E_0$ be a compact domain with smooth strictly convex boundary and $N_+$ a larger one with $N$ in its interior. We choose a smooth function $\chi\ge0$ on $\Nt_+$ with compact support whose translates by $\Gamma$ add up to one, and regard $\HH^3$ as a subset of $\R^{3,1}$. For $x\in\Nt_+$ let $D_\rho(x)\in\HH^3$ be the point on the ray generated by the timelike vector
\begin{equation}\label{eq:dev}
\sum_{\gamma\in\Gamma}\chi(\gamma^{-1}x)\,\rho(\gamma)\gamma^{-1}x .
\end{equation}
The sum is locally finite, $D_{\rho_0}$ is the inclusion, $D_\rho(\gamma x)=\rho(\gamma)D_\rho(x)$, and $D_\rho$ depends smoothly on $(\rho,x)$. For $\rho$ close to $\rho_0$ the map $D_\rho$ is therefore a local diffeomorphism, the induced hyperbolic metric on $N_+$ is close to the given one, and $\partial N$ is strictly convex for it. By global convexity $D_\rho$ is an isometry from $\Nt$ with the induced metric onto a closed convex set. It follows that $\rho$ is faithful and discrete, $E_\rho=\HH^3/\rho(\Gamma)$ is convex co-compact, and $N$ is mapped to a convex domain in $E_\rho$.

We extend this map to a homeomorphism
\[
k_\rho\colon\Eb_0\to\Eb_\rho
\]
that maps the exterior normal rays of $\partial N$ to those of the image, and put $\varphi_\rho=k_\rho\circ\varphi_0$. The lift of $k_\rho$ to the domains of discontinuity tends to the identity for $\rho\to\rho_0$, uniformly on compact subsets of $\Omega$.

\begin{lemma}\label{lem:nearby}
The following holds for all $\rho$ in a neighbourhood of $\rho_0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $k'_\rho\colon\Eb_0\to\Eb_\rho$ be another family of homeomorphisms that induce $\rho$ and whose lifts to $\Omega$ tend to the identity for $\rho\to\rho_0$, uniformly on compact subsets. Then $k'_\rho\circ\varphi_0$ is isotopic to $\varphi_\rho$ for $\rho$ close to $\rho_0$. In particular the class of $(E_\rho,\varphi_\rho)$ does not depend on $N$, $N_+$ and $\chi$. The same is true for homeomorphisms $k'_{\rho_n}$ that are given only for a sequence $\rho_n\to\rho_0$, for large $n$.
\item If $\rho_1$ is close to $\rho_0$, the structures that are obtained from $(E_{\rho_1},\varphi_{\rho_1})$ by the same construction are equivalent to the structures $(E_\rho,\varphi_\rho)$ for $\rho$ close to $\rho_1$.
\item If $\rho$ and $\rho'=a\rho a^{-1}$ with $a\in\Isom^+(\HH^3)$ are both close to $\rho_0$, then $(E_\rho,\varphi_\rho)$ and $(E_{\rho'},\varphi_{\rho'})$ are equivalent.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The homeomorphism $k_\rho^{-1}\circ k'_\rho$ of $\Eb_0$ is close to the identity on the closed surface $\partial\Eb_0$, and hence isotopic to the identity there. After an isotopy in a collar of the boundary it is the identity on $\partial\Eb_0$, and by Lemma~\ref{lem:isotopy} below it is isotopic to the identity.

(b) The homeomorphisms $k_\rho\circ k_{\rho_1}^{-1}\colon\Eb_{\rho_1}\to\Eb_\rho$ induce the change of the holonomy from $\rho_1$ to $\rho$, and since $D_\rho$ depends smoothly on $\rho$, their lifts to the domain of discontinuity tend to the identity for $\rho\to\rho_1$. We apply (a) to $(E_{\rho_1},\varphi_{\rho_1})$.

(c) If $\Gamma$ is trivial, there is nothing to prove. Suppose that the statement is false. Then there are $\rho_n\to\rho_0$ and $a_n$ with $\rho'_n=a_n\rho_na_n^{-1}\to\rho_0$ for which it does not hold. If $\Gamma$ is non-elementary, then $a_n\to\id$, and the homeomorphisms $a_n\circ k_{\rho_n}\colon\Eb_0\to\Eb_{\rho'_n}$, where $a_n$ denotes also the isometry $E_{\rho_n}\to E_{\rho'_n}$, satisfy the assumption in~(a), which can be applied to sequences as well. If $\Gamma$ is infinite cyclic, we may multiply $a_n$ from the right by elements of $\rho_n(\Gamma)$, which does not change the isometry $E_{\rho_n}\to E_{\rho'_n}$. Since $a_n$ maps the axis of $\rho_n(\Gamma)$ to that of $\rho'_n(\Gamma)$, we may therefore assume that the $a_n$ are bounded and, after passing to a subsequence, that they converge to an element $c$, which belongs to the centralizer of $\rho_0(\Gamma)$. We apply~(a) to $a_n\circ k_{\rho_n}\circ c^{-1}$. It follows that $a_n\circ k_{\rho_n}\circ\varphi_0$ is isotopic to $k_{\rho'_n}\circ c\circ\varphi_0$. The centralizer is connected, so $c$ is isotopic to the identity on $\Eb_0$, and $a_n\circ\varphi_{\rho_n}$ is isotopic to $\varphi_{\rho'_n}$, a contradiction.
\end{proof}

The sets of the classes of $(E_\rho,\varphi_\rho)$, for $\rho$ in small neighbourhoods of $\rho_0$, are by definition the neighbourhoods of $(E_0,\varphi_0)$ in $\CC$. By Lemma~\ref{lem:nearby}(a) and~(b) this defines a topology, and by~(c) the holonomy is a local homeomorphism.

The space $\CC$ is Hausdorff. Let $\Gamma$ be non-elementary. Structures with different holonomies have disjoint neighbourhoods, since the conjugacy classes of representations near those of $\CC$ form a Hausdorff space. If two marked structures have the same holonomy, we may assume that $E_0$ is the same for both, and if the structures that are obtained from them by the same maps $k_\rho$ are equivalent for one $\rho$, which by Lemma~\ref{lem:nearby}(c) is the only case to consider, the isometry in the definition commutes with the holonomy and is the identity, so that the two markings are isotopic. For elementary $\Gamma$ see below.

With these definitions the following holds.
\begin{enumerate}[label=\textup{(C\arabic*)}]
\item\label{C1} Near the holonomy of an element of $\CC$ the set $\Hom(\pi_1M,\Isom^+(\HH^3))/\mathrm{conj}$ is a smooth manifold with the tangent space $H^1(\pi_1M,\Ad)$, see~\cite{Kap01}, and so $\CC$ is a smooth manifold. If $\Gamma$ is non-elementary, all components $S_l$ of $S$ have genus $p_l\ge2$, and $\dim\CC=\sum_l(6p_l-6)$, the dimension of the Teichm\"uller space of $S$~\cite[Thm.~11.1]{Can10}.
\item\label{C2} Near $g_0\in\CC$ let $\m_g$ be the complete hyperbolic metrics on $M$ that are obtained by the maps $k_\rho$, where $\rho$ is a smooth family of representatives of the holonomies of $g$. On the interior of $N$ they depend smoothly on $g$. The domain $N$ can be chosen as large as we want, and we use the family only on compact sets, which we suppose to be contained in the interior of $N$. For $v\in T_g\CC$ let $\dot\m(v)$ be the derivative in the direction $v$. The class of $\dot\m(v)$ in $H^1(\pi_1M,\Ad)$ is zero only for $v=0$. In particular, if $\dot\m(v)=-\Lie_V\m_g$ for a vector field $V$ on an open connected subset of $M$ whose fundamental group is mapped onto that of $M$, then the variation of the developing map differs from an equivariant vector field by a Killing field, the cocycle of the holonomy is a coboundary, and $v=0$.
\end{enumerate}
If $M$ is a ball, $\CC$ is a point. If $\Mb$ is a solid torus, then $\CC=(0,\infty)\times\R$ with coordinates $g=(l,\alpha)$, and we use on $M=\R^2\times\R/\Z$ with polar coordinates $(r,\theta)$ and the coordinate $z$ the metrics
\begin{equation}\label{eq:torusmetric}
\m_g=dr^2+\sinh^2r\,(d\theta+\alpha\,dz)^2+l^2\cosh^2r\,dz^2 .
\end{equation}
The generator of the holonomy translates by $l$ and rotates by the angle $\alpha$. The parameter $\alpha$ is a real number and not only an angle, because a twist along the meridian disc changes the marking.

By $\zz=\zz(g)$ we denote the space of the Killing fields of $(M,\m_g)$. It is zero if $\Gamma$ is non-elementary, and it is $\so(3,1)$ for the ball. For the solid torus it has the dimension two, and for the metrics~\eqref{eq:torusmetric} it is generated by $\partial_\theta$ and $\partial_z$ for every $g$.

\subsection{Marked domains}\label{sec:marked}
Let $h$ be a path metric on $S$ that induces the topology. A \emph{marked domain} is a triple $(E,\varphi,X)$, where $(E,\varphi)$ is a marked structure and $X\colon S\to E$ is a homeomorphism onto the boundary of a compact convex domain $N\subset E$ with interior points, such that $\varphi|_S\colon S\to\partial\Eb$ is isotopic to the composition of $X$ and the identification of $\partial N$ with $\partial\Eb$. Two marked domains are equivalent if there is an isometry $a\colon E\to E'$ with $a\circ X=X'$; then $a\circ\varphi$ and $\varphi'$ are isotopic on $S$, and by Lemma~\ref{lem:isotopy} below, applied after an isotopy in a collar of the boundary, they are isotopic. We write $(g,X)$ for $(E,\varphi,X)$ if $\m_g$ represents $(E,\varphi)$, and regard $X$ as a map to $M$. The domain realizes $h$ if $X$ is an isometry from $(S,h)$ to $\partial N$ with its path metric.

The isotopy class of $X$ is an element of the mapping class group of $S$, and not only a homotopy class of maps to $M$. This is important for compressible boundary, where a twist along a disc is homotopic to the identity in $M$ but changes the marking.

\begin{theorem}\label{thm:marked}
Let $\Mb$ be orientable, and let $(g_0,X_0)$ and $(g_1,X_1)$ be marked domains that realize the same metric $h$ on $S$. Then they are equivalent.
\end{theorem}

The proof is given in Sections~\ref{sec:base} to~\ref{sec:proof}. We now deduce Theorem~\ref{thm:main}. The proof of the following lemma for non-elementary $\Gamma$ is similar to that of~\cite[Lemma~5.5]{TomV}, where singular lines are allowed.

\begin{lemma}\label{lem:isotopy}
Let $\Mb$ be a compact manifold with non-empty boundary, orientable or not, that is homeomorphic to $\Eb$ for a manifold $E=\HH^3/\Gamma$ with a torsion-free convex co-compact group $\Gamma$. Let $\phi$ be a homeomorphism of $\Mb$ that is the identity on $\partial\Mb$. Then $\phi$ is homotopic to the identity relative to $\partial\Mb$. If $\Mb$ is orientable or $\Gamma$ is elementary, $\phi$ is isotopic to the identity by homeomorphisms that are the identity on $\partial\Mb$.
\end{lemma}
\begin{proof}
We write $S=\partial\Mb$ and $\Mb=\Eb$. The manifold $\Mb$ is irreducible, and it contains no two-sided projective plane, since $\Gamma$ has no torsion. If $\Mb$ is a ball, the lemma is Alexander's trick. If $\Mb$ is a solid torus or a solid Klein bottle, let $\Delta$ be a meridian disc. The discs $\phi(\Delta)$ and $\Delta$ have the same boundary, and since $\Mb$ is irreducible, they are isotopic relative to the boundary. We may assume that $\phi$ is the identity on $\Delta$, cut along $\Delta$, and apply Alexander's trick.

Let $\Gamma$ be non-elementary. We first show that $\phi$ has a lift to the universal cover that is the identity on the whole preimage of $S$. By an isotopy we may assume that $\phi$ is the identity in a neighbourhood of $S$. Let $\tilde\phi$ be the lift of $\phi$ to $\HH^3$ that is the identity near one component $\Omega_0$ of $\Omega$. It is equivariant with respect to an automorphism of $\Gamma$, and outside the preimage of a compact set it is locally equal to elements of $\Gamma$. Therefore $\tilde\phi$ and $\tilde\phi^{-1}$ are uniformly continuous, $\tilde\phi$ is a quasi-isometry, and it extends to a quasiconformal homeomorphism of the sphere at infinity. Near each component of $\Omega$ the map $\tilde\phi$ is an element of $\Gamma$. The extension preserves the orientation, because it is the identity on $\Omega_0$, and it is conformal on $\Omega$. The limit set of $\Gamma$ has measure zero by a theorem of Ahlfors~\cite{Ahl66}, since $\Gamma$ is geometrically finite and $\Omega\ne\emptyset$. So the extension is a M\"obius transformation, and it is the identity, since it is the identity on $\Omega_0$. Hence the element of $\Gamma$ that is equal to $\tilde\phi$ near a component of $\Omega$ is the identity on this component, and it is the unit element.

It follows that $\tilde\phi$ commutes with $\Gamma$ and that $\phi$ is homotopic to the identity relative to $S$, because $\Mb$ is aspherical: on an arc with endpoints in $S$ the homotopy exists since the lift is the identity on the preimage of $S$, and it is extended over cells of higher dimension.

This proves the first statement. For the second one let $\Mb$ be orientable. Suppose that $S$ is compressible, and let $\Delta$ be a compressing disc. As before we may assume that $\phi$ is the identity on $\Delta$; it does not exchange the sides of $\Delta$, since it is the identity on $S$. The lift $\tilde\phi$ is the identity on the preimage of $S\cup\Delta$, because the lifts of $\Delta$ are determined by their boundary curves. We cut $\Mb$ along $\Delta$. The fundamental groups of the pieces inject into $\Gamma$, and the restriction of $\phi$ to the pieces has a lift that is the identity on the preimage of the boundary. After finitely many steps every piece is a ball or has incompressible boundary. On balls we use Alexander's trick. Let $Z$ be a piece of the second kind. It is irreducible, and it is a Haken manifold, since its boundary is not empty and incompressible. As above $\phi|_Z$ is homotopic to the identity relative to $\partial Z$. By a theorem of Waldhausen, Hatcher and Ivanov, in the form of~\cite[Thm.~6.6]{Sur26}, a diffeomorphism of $Z$ that is the identity on $\partial Z$ and homotopic to the identity relative to $\partial Z$ is isotopic to the identity relative to $\partial Z$. This is true for homeomorphisms as well. The inclusions of the groups of diffeomorphisms of $Z$ and of $\partial Z$ in the groups of homeomorphisms are weak homotopy equivalences, by a theorem of Cerf for $Z$, see~\cite[Sec.~1.1]{Sur26}, and by classical results for surfaces. The restriction maps to $\partial Z$ are fibrations over unions of components. By the five lemma, applied to the exact sequences of these fibrations, the inclusion for the subgroups of the maps that are the identity on $\partial Z$ is a weak homotopy equivalence, too. So $\phi|_Z$ is isotopic relative to $\partial Z$ to a diffeomorphism, and the theorem applies to it.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} from Theorem~\ref{thm:marked}]
We change $f$ by an isotopy in a collar of the boundary and assume that $f=\iota$ on $\partial N^1$. Let first $N^1$ be orientable. Let $N^k\subset E^k$ be as in Section~\ref{sec:cc}, $\Mb=N^1$ and $S=\partial N^1$ with its path metric $h$. By the product structure of the complements the inclusion of $N^k$ in $\Eb^k$ is isotopic to a homeomorphism $\varphi^k\colon N^k\to\Eb^k$ whose restriction to $\partial N^k$ is the identification of $\partial N^k$ with $\partial\Eb^k$. We choose the orientation of $E^2$ such that $\varphi^2\circ f$ preserves the orientation. Then $(E^1,\varphi^1)$ with the inclusion $X_0$ of $S$ and $(E^2,\varphi^2\circ f)$ with $X_1=\iota$ are marked domains that realize $h$. By Theorem~\ref{thm:marked} there is an isometry $a\colon E^1\to E^2$ with $a\circ X_0=X_1$. It maps $\partial N^1$ to $\partial N^2$ and hence $N^1$ to $N^2$, and $F=a|_{N^1}$ extends $\iota$. The homeomorphism $f^{-1}\circ F$ of $N^1$ is the identity on the boundary. Lemma~\ref{lem:isotopy} shows that $F$ is isotopic to $f$.

If $N^1$ is not orientable, let $\widehat N^k\to N^k$ be the orientation coverings, $\tau_k$ their covering transformations, and $\hat f$ a lift of $f$. It satisfies $\hat f\tau_1=\tau_2\hat f$, and its restriction to the boundary is a lift $\hat\iota$ of $\iota$. The orientable case gives an isometry $\widehat F\colon\widehat N^1\to\widehat N^2$ that extends $\hat\iota$. The isometries $\widehat F\tau_1$ and $\tau_2\widehat F$ agree on the boundary, and both map the interior side of the boundary to the interior side. Therefore they are equal. So $\widehat F$ induces an isometry $F\colon N^1\to N^2$ that extends $\iota$. By Lemma~\ref{lem:isotopy}, applied to $f^{-1}\circ F$, it is homotopic to $f$ relative to the boundary, and isotopic to $f$ if $N^1$ is a solid Klein bottle.
\end{proof}

\begin{remark}\label{rem:hatcher}
Let $\Mb$ be non-orientable and $\Gamma$ non-elementary. The proof of Lemma~\ref{lem:isotopy} reduces the isotopy to the case of incompressible boundary also here, and $\Mb$ contains no two-sided projective plane. For $P^2$-irreducible manifolds the step from a homotopy to an isotopy is attributed to Waldhausen, Heil and Hatcher, see~\cite{Wal68,Hei69,Hat76}. With it the isometry $F$ in Theorem~\ref{thm:main} is isotopic to $f$ in all cases. We have not used this in the statement of the theorem. In the rest of the paper the second statement of Lemma~\ref{lem:isotopy} is used only for orientable manifolds.
\end{remark}

From now on, except in Section~\ref{sec:corollaries}, $\Mb$ is orientable.
\space
\section{The energy identity}\label{sec:identity}

\subsection{Deformations}\label{sec:deform}
Let $N$ be a smooth strictly convex compact domain in $(M,\m_g)$, given by $X\colon S\to M$. We consider an infinitesimal deformation $(v,Z)$, where $v\in T_g\CC$ and $Z$ is a smooth vector field along $\partial N$. It is the derivative at $t=0$ of a path $(g_t,X_t)$ with $\dot g=v$ and $\dot X=Z$; for given $(v,Z)$ such a path exists, for example with $X_t=\exp(tZ)$. Let $h_t=X_t^*\m_{g_t}$ be the induced metrics and $B_t$ the shape operators, both regarded as tensors on $S$, and let $s=h^{-1}\dot h$ and $\dot B$ be the derivatives. They depend only on $(v,Z)$. We identify $S$ with $\partial N$ by $X$.

For $1$-forms on $N$ with values in $TN$, and in particular for symmetric bilinear forms, $d^D$ is the exterior derivative defined by $D$; for a bilinear form $\eta$ regarded as an endomorphism,
\[
(d^D\eta)(X,Y)=(D_X\eta)Y-(D_Y\eta)X .
\]
The norm of $d^D\eta$ is $|d^D\eta|^2=\sum_{i<k}|(d^D\eta)(e_i,e_k)|^2$ for an orthonormal frame.

\begin{proposition}\label{prop:identity}
There is a unique smooth vector field $V$ on $N$ whose tangential part on $\partial N$ is that of $Z$ and for which $\dot g:=\dot\m(v)+\Lie_V\m_g$ is TT. Let $V-Z=f\nn$ on $\partial N$, let $W$ be the tangential part of $\dot g(\nn)$, and let $w=W-2\nabla f$. Then the number
\begin{equation}\label{eq:Q}
Q:=\int_N\bigl(|d^D\dot g|^2+|\dot g|^2\bigr)dv+\int_{\partial N}\bigl(4Hf^2+\langle Pw,w\rangle\bigr)da\ \ge0
\end{equation}
satisfies
\begin{equation}\label{eq:identity}
Q=2\int_{\partial N}\tr(s\dot B)\,da+\int_{\partial N}\tr(s^2B)\,da-2\int_{\partial N}\langle\dvg s_0,w\rangle\,da .
\end{equation}
\end{proposition}

If $s_0$ is TT, and in particular if $s$ is a multiple of the identity at each point, then
\begin{equation}\label{eq:identityTT}
Q=2\int_{\partial N}\tr(s\dot B)\,da+\int_{\partial N}\tr(s^2B)\,da .
\end{equation}
For traceless $s$ the second term is $\frac12\int H|s|^2da$, and~\eqref{eq:identityTT} is the formula of Dular and Schlenker~\cite[(30)]{DS26}. In the proof we follow their integration by parts. The trace of $s$ gives additional terms, and we show that they cancel, except for those in~\eqref{eq:identity}.

\begin{proof}
\emph{The gauge.} For a symmetric bilinear form $\eta$ let $\mathrm{Bi}(\eta)=\dvg\eta-\frac12d\tr\eta$. Since the Ricci tensor is $-2\m_g$, we have $\mathrm{Bi}(\Lie_V\m_g)=\Delta V-2V$. We solve
\begin{equation}\label{eq:gauge}
\begin{aligned}
-\Delta V+2V&=\mathrm{Bi}(\dot\m(v))&&\text{in }N,\\
V^\top=Z^\top,\quad\langle D_\nn V,\nn\rangle+H\langle V,\nn\rangle&=-\tfrac12\tr\dot\m(v)-\dvg_{\partial N}Z^\top&&\text{on }\partial N .
\end{aligned}
\end{equation}
This is the Euler--Lagrange equation of a functional with the quadratic part
\[
\int_N\bigl(|DV|^2+2|V|^2\bigr)dv+\int_{\partial N}H\langle V,\nn\rangle^2da
\]
on the vector fields with vanishing tangential part on $\partial N$. It is coercive because $H\ge0$, and there is a unique solution, which is smooth. On $\partial N$ we have $\dvg V=\dvg_{\partial N}V^\top+H\langle V,\nn\rangle+\langle D_\nn V,\nn\rangle$. So the last condition says that $\tau=\tr\dot g$ is zero on $\partial N$. The tensor $\dot g$ is a variation through hyperbolic metrics, and it satisfies the linearization of $\mathrm{Ric}=-2\m$. With $\mathrm{Bi}(\dot g)=0$ this equation is
\[
\Delta\dot g=-2\dot g+2\tau\m_g .
\]
The trace gives $\Delta\tau=4\tau$, so $\tau=0$, and then $\dvg\dot g=0$. Conversely, if $\dot g$ is TT, then $V$ satisfies~\eqref{eq:gauge}, which proves the uniqueness. For TT tensors a commutation of derivatives gives $(d^D)^*d^D\dot g=-\Delta\dot g-3\dot g$, and hence
\begin{equation}\label{eq:harmonic}
(d^D)^*d^D\dot g=-\dot g .
\end{equation}

\emph{Boundary terms.} Let $\dot g_\top$ be the tangential part of $\dot g$ on $\partial N$. The deformation $\dot g$ differs from the one defined by $(v,Z)$ by the displacement $f\nn$ of the boundary, and the tangential part of $\Lie_{f\nn}\m_g$ is $2fB$. Since $\tr\dot g=0$,
\begin{equation}\label{eq:gtop}
\dot g_\top=s+2fB,\qquad\dot g(\nn,\nn)=-\tr s-2fH .
\end{equation}
Let $\Xi=d^D\dot g$. From $D_\xi\nn=B\xi$ we obtain for tangential $\xi$
\[
(D_\xi\dot g)(\nn,\nn)=\langle\nabla(\dot g(\nn,\nn))-2BW,\xi\rangle,\qquad
0=(\dvg\dot g)^\top=((D_\nn\dot g)\nn)^\top+\dvg\dot g_\top+HW+BW .
\]
Therefore $\langle \Xi(\nn,\xi),\nn\rangle=-\langle\dvg\dot g_\top+\nabla(\dot g(\nn,\nn))+PW,\xi\rangle$. By the Codazzi equation $\dvg B=\nabla H$, and $\dvg(2fB)-\nabla(2fH)=-2P\nabla f$. So
\begin{equation}\label{eq:beta}
\langle \Xi(\nn,\xi),\nn\rangle=-\langle Pw+\beta,\xi\rangle,\qquad\beta=\dvg s-\nabla\tr s .
\end{equation}
Let $\Phi$ be the endomorphism of $T\partial N$ defined by the tangential part of $\Xi(\nn,\cdot)$, and let $(e_1,e_2)$ be an orthonormal frame of $T\partial N$. The $(\nn,\nn)$-component of~\eqref{eq:harmonic} is
\[
-\sum_i\langle(D_{e_i}\Xi)(e_i,\nn),\nn\rangle=\tr s+2fH .
\]
We differentiate the function $\langle \Xi(e_i,\nn),\nn\rangle=\langle Pw+\beta,e_i\rangle$. Since $B$ is symmetric and $\Xi$ is alternating,
\[
\Xi(\nn,\nn)=0,\qquad\sum_i\langle \Xi(e_i,Be_i),\nn\rangle=0 .
\] The remaining term is $\sum_i\langle \Xi(e_i,\nn),Be_i\rangle=-\tr(\Phi B)$. The result is
\begin{equation}\label{eq:traceB}
\tr(\Phi B)+\dvg(Pw+\beta)+2Hf+\tr s=0 .
\end{equation}

\emph{Integration by parts.} By~\eqref{eq:harmonic} and~\eqref{eq:beta}
\[
\int_N\bigl(|\Xi|^2+|\dot g|^2\bigr)dv=\int_{\partial N}\sum_i\langle \Xi(\nn,e_i),\dot g(e_i)\rangle\,da=\int_{\partial N}\bigl(\tr(\Phi\dot g_\top)-\langle Pw+\beta,W\rangle\bigr)da .
\]
We insert $\dot g_\top=s+2fB$, use~\eqref{eq:traceB} for $2f\tr(\Phi B)$ and integrate $-2f\dvg(Pw+\beta)$ by parts. With $w=W-2\nabla f$ this gives
\begin{equation}\label{eq:parts}
Q+\int_{\partial N}\bigl(\langle\beta,w\rangle+2f\tr s\bigr)da=\int_{\partial N}\tr(s\Phi)\,da .
\end{equation}

\emph{The right side.} Let $B'$ be the variation of the shape operator that is defined by $\dot g$ if $\partial N$ is fixed. The variation of the normal vector is $-W-\frac12\dot g(\nn,\nn)\nn$, and $\II(\xi,\eta)=-\langle D_\xi\eta,\nn\rangle$. With the formula for the variation of the connection we get
\begin{align}
2B'&=(D_\nn\dot g)_\top-\nabla W-(\nabla W)^*-\dot g(\nn,\nn)B+B\dot g_\top-\dot g_\top B,\label{eq:Bprime}\\
\Phi&=(D_\nn\dot g)_\top-\nabla W-\dot g(\nn,\nn)B+\dot g_\top B .\notag
\end{align}
To check the first formula, note that the variation of $\II$ is
\[
\tfrac12\bigl((D_\nn\dot g)(\xi,\eta)-(D_\xi\dot g)(\nn,\eta)-(D_\eta\dot g)(\nn,\xi)\bigr)+\tfrac12\dot g(\nn,\nn)\II(\xi,\eta),
\]
that $(D_\xi\dot g)(\nn,\eta)=\langle\nabla_\xi W,\eta\rangle+\dot g(\nn,\nn)\II(\xi,\eta)-\langle\dot g_\top B\xi,\eta\rangle$, and that $B'$ is the variation of $\II$ minus $\dot g_\top B$. It follows that
\[
\Phi=2B'+(\nabla W)^*-B\dot g_\top+2\dot g_\top B .
\]
A displacement of the surface by $f\nn$ changes the shape operator by $-\Hess f+f(\id-B^2)$. So $B'=\dot B-\Hess f+f(\id-B^2)$. We insert this and $\dot g_\top=s+2fB$. The terms with $f\tr(sB^2)$ have the coefficients $-2$, $-2$ and $4$, and we obtain
\[
\tr(s\Phi)=2\tr(s\dot B)+\tr(s^2B)+2f\tr s+\langle s,\nabla w\rangle .
\]
The integral of the last term is $-\int\langle\dvg s,w\rangle da$. In~\eqref{eq:parts} the terms with $f\tr s$ cancel, and
\[
Q=2\int\tr(s\dot B)\,da+\int\tr(s^2B)\,da-\int\langle\beta+\dvg s,w\rangle\,da .
\]
In dimension two $\beta+\dvg s=2\dvg s-\nabla\tr s=2\dvg s_0$. Finally $Q\ge0$, since $H$ and $P$ are non-negative for $B\ge0$.
\end{proof}

As a check, let $N$ be a ball of radius $r$ in $\HH^3$ and let $Z=\psi\nn$ with a function $\psi$. Then $V=0$, $f=-\psi$, $w=2\nabla\psi$ and $s=2c\psi\id$ with $c=\coth r$. Both sides of~\eqref{eq:identityTT} are equal to $8c\int\psi^2da+4c\int|\nabla\psi|^2da$.

\begin{corollary}\label{cor:rigid}
If $\dot h=0$ for a deformation $(v,Z)$ of a smooth strictly convex domain, then $v=0$, $Z$ is the restriction of a Killing field of $(M,\m_g)$, and $\dot B=0$.
\end{corollary}
\begin{proof}
By~\eqref{eq:identityTT} with $s=0$ we have $Q=0$. So $\dot g=0$ and $f=0$, because $H>0$. Hence $\dot\m(v)=-\Lie_V\m_g$ on $N$. Since $\pi_1(N)=\pi_1(M)$, \ref{C2} gives $v=0$. Then $V$ is a Killing field on $N$, which extends to $M$, and $Z=V$ on $\partial N$.
\end{proof}

\subsection{Integration in time}\label{sec:time}
\begin{lemma}\label{lem:time}
Let $(g_t,X_t)$, $t\in[a,b]$, be a smooth path of smooth strictly convex marked domains for which $s_0$ is TT at each time. Then
\begin{equation}\label{eq:time}
\int_a^bQ\,dt\le8\Bigl(\max_{t=a,b}\int_S|s|H\,da+\int_a^b\!\!\int_S\bigl(|\dot s|+|s|^2\bigr)H\,da\,dt\Bigr).
\end{equation}
\end{lemma}
\begin{proof}
The derivative of $da$ is $\frac12\tr(s)\,da$. So
\[
\frac d{dt}\int_S\tr(sB)\,da=\int_S\bigl(\tr(\dot sB)+\tr(s\dot B)+\tfrac12\tr(s)\tr(sB)\bigr)da,
\]
and~\eqref{eq:identityTT} gives
\[
\int_a^bQ\,dt=2\Bigl[\int_S\tr(sB)\,da\Bigr]_a^b+\int_a^b\!\!\int_S\bigl(-2\tr(\dot sB)-\tr(s)\tr(sB)+\tr(s^2B)\bigr)da\,dt .
\]
Since $B\ge0$, we have $|\tr(AB)|\le|A|H$ for every endomorphism $A$, and the lemma follows.
\end{proof}

\subsection{The mean curvature of small balls}\label{sec:meancurv}
\begin{lemma}\label{lem:mean}
Let $N$ be a smooth strictly convex compact domain in a complete hyperbolic manifold, $r>0$, and let $\cB$ be a ball of radius $r$ in $\partial N$ for the path metric. Then
\[
\int_{\cB}H\,da\le4\pi\sinh2r .
\]
\end{lemma}
The position of $N$ and the injectivity radius of $\partial N$ do not enter. For whole boundaries of convex bodies the monotonicity in the first step is contained in work of Mazzoli~\cite[Prop.~2.6]{Maz21} on the dual volume; see also~\cite{DS26}. For balls of small radius the estimate is used in the same way in the proof of~\cite[Prop.~2.7]{TomS}.
\begin{proof}
\emph{Step 1.} Let $A\subset L$ be compact convex bodies in $\HH^3$ with smooth and strictly convex boundary. We show that $\int_{\partial A}H\,da\le\int_{\partial L}H\,da$. In the projective model let $A_t=(1-t)A+tL$ for $0\le t\le1$. The boundaries are smooth and strictly convex, because the support functions are added and strict convexity is invariant under projective maps. Since $A\subset L$, the sets $A_t$ increase with $t$, and the boundary moves with a normal speed $f\ge0$. From $\dot B=-\Hess f+f(\id-B^2)$ we get $\dot H=-\Delta f+f(2-|B|^2)$, and $(da)^{\cdot}=fH\,da$. Therefore
\[
\frac d{dt}\int H\,da=\int f\,(2-|B|^2+H^2)\,da=2\int f\,(1+\det B)\,da\ge0 .
\]

\emph{Step 2.} Let $\tilde x\in\partial\Nt$ be a point over the centre of $\cB$. We lift shortest curves and see that $\cB$ is covered by the ball of radius $r$ around $\tilde x$ for the path metric of $\partial\Nt$. It is contained in the compact set
\[
F=\{y\in\partial\Nt:d(\tilde x,y)\le r\}.
\]
Let $r'>r$, and let $L$ be the ball of radius $r'$ around $\tilde x$ in $\HH^3$. We construct a convex body $A\subset\Nt\cap L$ with smooth strictly convex boundary such that $\partial A$ contains a neighbourhood of $F$ in $\partial\Nt$. In the projective model let the origin be an interior point of $\Nt\cap L$, let $p_1$ and $p_2$ be the gauge functions of $\Nt$ and $L$, and let $\phi_k=p_k^2-1$. These functions are convex, and they are smooth with positive definite Hessian near the points of $\partial\Nt$ and $\partial L$, respectively. For small $\eps>0$ let $\mu_\eps$ be a smooth convex function on $\R^2$ that is non-decreasing in both variables and satisfies
\[
\max(a,b)\le\mu_\eps(a,b)\le\max(a,b)+\eps,\qquad\mu_\eps(a,b)=\max(a,b)\ \text{ if }|a-b|\ge\eps .
\]
Let $A=\{\mu_\eps(\phi_1,\phi_2)\le0\}$. It is a compact convex subset of $\Nt\cap L$ with the origin in its interior. Near a point of $\partial A$ the function $\mu_\eps(\phi_1,\phi_2)$ depends only on those $\phi_k$ that are at least $-2\eps$ there. If $\eps$ is small, these are smooth with positive definite Hessian, and so is $\mu_\eps(\phi_1,\phi_2)$. Its gradient is not zero on $\partial A$, since the function is convex and negative at the origin. So $\partial A$ is smooth and strictly convex. On $F$ we have $\phi_1=0$ and $\phi_2\le-c<0$. For $\eps<c$ the set $F$ is contained in $\partial A$, together with a neighbourhood in $\partial\Nt$.

\emph{Step 3.} By the first two steps
\[
\int_{\cB}H\,da\le\int_{\partial A}H\,da\le\int_{\partial L}H\,da=2\coth(r')\cdot4\pi\sinh^2r'=4\pi\sinh2r' .
\]
We let $r'\to r$.
\end{proof}
\space
\section{Smooth metrics}\label{sec:smooth}

\subsection{The theorem}\label{sec:smooththm}
Let $\cH$ be the space of the smooth metrics on $S$ of curvature $K>-1$, and let $\cG$ be the set of equivalence classes of marked domains $(g,X)$ for which $X$ is a smooth embedding and the domain is strictly convex. Both have the $C^\infty$ topology. Let
\[
F\colon\cG\to\cH,\qquad F(g,X)=X^*\m_g .
\]
We do not divide $\cH$ by diffeomorphisms.

\begin{theorem}\label{thm:F}
The map $F$ is a homeomorphism. For every path of metrics in $\cH$ that is smooth in all variables, the preimages are represented by a path $(g_t,X_t)$ that is smooth in all variables.
\end{theorem}

Theorem~\ref{thm:smooth} is a reformulation: a marked domain is the same as a hyperbolic metric on $\Mb$ with convex boundary, up to isometries that are the identity on $S$ and isotopic to the identity. The proof is given in the following subsections. We show that $F$ is a local homeomorphism with smooth lifts of paths (Proposition~\ref{prop:local}), that it is proper (Proposition~\ref{prop:proper}), that $\cG$ is connected and not empty (Proposition~\ref{prop:connected}), and that $\cH$ is simply connected (Lemma~\ref{lem:simply}). The conclusion is drawn in Section~\ref{sec:covering}.

\subsection{The shape operator as the unknown}\label{sec:shape}
Let $S_l$ be a component of $S$, of genus $p$. In this subsection we write $S$ for $S_l$. For a metric $h$ of curvature $K>-1$ we consider endomorphism fields $B$ that are self-adjoint and positive for $h$ and satisfy
\begin{equation}\label{eq:gc}
d^\nabla B=0,\qquad\det B=K+1 .
\end{equation}
By the fundamental theorem for surfaces a solution determines an immersion of the universal cover of $S$ into $\HH^3$ with the metric $h$ and the shape operator $B$, which is equivariant with respect to a representation $\rho_B$ of $\pi_1(S)$ and unique up to isometries. We need this theorem in the following form. Let $\HH^3\subset\R^{3,1}$, and let $\mathcal E=TS\oplus\R\nn\oplus\R\mathsf f$ be the vector bundle over $S$ with the Lorentzian metric for which $\nn$ is a unit spacelike and $\mathsf f$ a unit timelike vector and the sum is orthogonal. For $\xi,\eta$ tangential let
\begin{equation}\label{eq:flat}
D^B_\xi\mathsf f=\xi,\qquad D^B_\xi\nn=B\xi,\qquad D^B_\xi\eta=\nabla_\xi\eta+\langle\xi,\eta\rangle\mathsf f-\langle B\xi,\eta\rangle\nn .
\end{equation}
This is a metric connection. If $B$ is self-adjoint and $\det B=K+1$, its curvature is
\begin{equation}\label{eq:curv}
\mathcal F(\xi,\eta)=\pm\,\nn\wedge(d^\nabla B)(\xi,\eta)
\end{equation}
with values in $\so(\mathcal E)\cong\Lambda^2\mathcal E$. Solutions of~\eqref{eq:gc} correspond to flat connections, and $\rho_B$ is the holonomy.

\emph{The linearization.} Let $B$ be a solution, let $E_B$ be the bundle of the self-adjoint endomorphisms $A$ with $\tr(\adj(B)A)=0$, and let
\[
\Psi A=d^\nabla A,\qquad A\in E_B .
\]
The symbol of $\Psi$ is injective: if $d^\nabla A$ has zero symbol for a covector $\xi\ne0$, then $A=c\,\xi\otimes\xi$, and $\tr(\adj(B)A)=0$ gives $c=0$. Hence $\Psi$ is an elliptic operator between bundles of rank two. We deform it through elliptic operators by $B_\tau=(1-\tau)B+\tau\id$. For $\tau=1$ it is the operator $\bar\partial$ on quadratic differentials, and the index of $\Psi$ is $6p-6$.

\emph{The cokernel.} Let $Y$ be a vector field with $\int\langle d^\nabla A,Y\rangle=0$ for all sections $A$ of $E_B$, where $2$-forms are identified with functions by $da$, and let $X=JY$ with the complex structure $J$ of $h$. An integration by parts shows that the symmetric part of $\nabla Y\,J$ is at each point a multiple of $\adj B$, and by conjugation with $J$ this is equivalent to
\begin{equation}\label{eq:coker}
\Lie_Xh=\phi\,h(B\cdot,\cdot)
\end{equation}
with a function $\phi$. The field $Z=X-\frac\phi2\nn$ along the immersion then satisfies $\dot h=0$, because a displacement by $u\nn$ changes $h$ by $2u\,h(B\cdot,\cdot)$. In a conformal coordinate $\zeta$ let $X=\chi\partial_\zeta$. We eliminate $\phi$ from~\eqref{eq:coker} and obtain
\begin{equation}\label{eq:beltrami}
|\partial_{\bar\zeta}\chi|\le k|\partial_\zeta\chi|+C|\chi|,\qquad k=\max_S\frac{b_1-b_2}{b_1+b_2}<1,
\end{equation}
where $b_1\ge b_2>0$ are the eigenvalues of $B$. This means that $\partial_{\bar\zeta}\chi=a_1\partial_\zeta\chi+a_2\chi$ with bounded measurable functions $a_1,a_2$ and $|a_1|\le k$. By the similarity principle of Bers and Nirenberg~\cite{BN55}, see~\cite[Thm.~3.1]{Aless10}, locally $\chi=e^{a}\,(G\circ\omega)$ with a continuous function $a$, a holomorphic function $G$ and a quasiconformal homeomorphism $\omega$. If $X\ne0$, its zeros are isolated and have positive index, and by the theorem of Poincar\'e and Hopf the sum of the indices is $2-2p$.

\begin{lemma}\label{lem:coker}
Let $B$ be the shape operator of a component of the boundary of a smooth strictly convex marked domain in $(M,\m_g)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $p\ge2$, then $\Psi$ is onto and $\dim\ker\Psi=6p-6$.
\item If $p=1$, then $\dim\ker\Psi=2$, and the space of the solutions of~\eqref{eq:coker} consists of the tangential parts of the elements of $\zz(g)$ and has the dimension two.
\item If $p=0$, then $\ker\Psi=0$, and the space of the solutions of~\eqref{eq:coker} consists of the tangential parts of the Killing fields of $\HH^3$ and has the dimension six.
\end{enumerate}
\end{lemma}
\begin{proof}
If $\kappa$ is a Killing field, its restriction to the surface is $\kappa^\top+u\nn$ with $\Lie_{\kappa^\top}h=-2u\,h(B\cdot,\cdot)$. The tangential parts of the Killing fields that are defined on the surface therefore satisfy~\eqref{eq:coker}. If $\kappa^\top=0$, then $uB=0$ and $u=0$, so that $\kappa=0$.

If $p\ge2$, then $X=0$, since $2-2p<0$, and (a) follows from the index. If $p=1$, then $X$ has no zeros unless it vanishes identically. So the evaluation at a point is injective on the space of solutions, whose dimension is therefore at most two. As $\dim\zz=2$, (b) follows, and $\dim\ker\Psi=2$ because the index is zero. If $p=0$, then $M$ is a ball, and the domain has only one boundary component. By Corollary~\ref{cor:rigid} the field $Z=X-\frac\phi2\nn$ is a Killing field. The cokernel therefore has the dimension six, and the index is $-6$.
\end{proof}

\subsection{The space of solutions}\label{sec:solutions}
Let $(g_*,X_*)\in\cG$, and let $h_*$ and $B_*$ be the metric and the shape operator on the component $S$ of genus $p$. We choose a finite dimensional space $\mathcal W$ of smooth $2$-forms with values in $TS$ that is mapped isomorphically to the cokernel of $\Psi$ for $B_*$. For $p\ge2$ we have $\mathcal W=0$. Fix $\delta\in(0,1)$. We consider the equations
\begin{equation}\label{eq:weak}
d^\nabla B\in\mathcal W,\qquad\det B=K_h+1 .
\end{equation}

\begin{proposition}\label{prop:solutions}
In a neighbourhood of $(h_*,B_*)$ for the norms of $C^{3,\delta}$ and $C^{1,\delta}$ the solutions $(h,B)$ of~\eqref{eq:gc} form a smooth Banach submanifold, whose projection to $h$ is a submersion onto a neighbourhood of $h_*$ with fibres of dimension $\dim\ker\Psi$. The tangent space of the fibre at $(h_*,B_*)$ is $\ker\Psi$. For smooth $h$ the solutions $B$ are smooth. If $h$ depends smoothly on finitely many parameters, there are locally solutions $B$ that depend smoothly on them, in all variables, with a given initial value.
\end{proposition}
\begin{proof}
\emph{Step 1. The weaker system.} By a smooth family of bundle isomorphisms we identify the self-adjoint endomorphisms for $h$ with those for $h_*$. The map
\[
(h,B)\mapsto\bigl(d^\nabla B,\ \det B-K_h-1\bigr)\in C^{0,\delta}\times C^{1,\delta}
\]
is smooth. Its derivative with respect to $B$ is $A\mapsto(d^\nabla A,\tr(\adj(B)A))$. The second equation can be solved by a multiple of $B$, and it follows that this derivative is onto modulo $\mathcal W\times0$, with the kernel $\ker\Psi$. By the implicit function theorem the solutions of~\eqref{eq:weak} form a submanifold with the stated properties. If $h$ is smooth, they are smooth by elliptic regularity. The condition that the derivative is onto modulo $\mathcal W$ and the dimension of its kernel are stable in a neighbourhood for the norms above. For a smooth pair $(h,B)$ in this neighbourhood the same is true in $C^{k+2,\delta}\times C^{k,\delta}$ for every $k$ by elliptic regularity, and the implicit function theorem in these spaces shows that the solutions depend smoothly on parameters in every norm.

\emph{Step 2.} We claim that every solution of~\eqref{eq:weak} close to $(h_*,B_*)$ satisfies $d^\nabla B=0$. For $p\ge2$ there is nothing to prove. Let $p\le1$ and $\omega=d^\nabla B\in\mathcal W$. A metric isomorphism of bundles that is close to the identity carries $D^B$ to a connection $D_0+c$ on $\mathcal E$, where $D_0=D^{B_*}$ is flat and $c$ is a small $1$-form with values in $\so(\mathcal E)$, and
\[
\mathcal F=d_0c+\tfrac12[c,c].
\]
Let $\mathfrak p$ be the space of the parallel sections of $\so(\mathcal E)$ for $D_0$. A parallel section is a Killing field, defined along the surface. So $\mathfrak p=\so(3,1)$ for $p=0$ and $\mathfrak p=\zz$ for $p=1$; in the second case the meridian acts trivially, the longitude is loxodromic, and $\mathfrak p$ is the Lie algebra of its centralizer, which is a Cartan subalgebra of $\so(3,1)\cong\mathfrak{sl}_2(\C)$.

Let $d_0^*$ be the adjoint of $d_0$ for a positive definite metric on $\mathcal E$. We put $\hh=0$ for $p=0$. For $p=1$ let $dx$ and $dy$ be closed $1$-forms on the torus whose classes form a basis of $H^1(S,\R)$, and let $\hh$ be the space of the forms $\kappa_1dx+\kappa_2dy$ with $\kappa_1,\kappa_2\in\zz$. We claim that
\begin{equation}\label{eq:split}
\Omega^1(\so(\mathcal E))=\im d_0\oplus\hh\oplus\im d_0^* ,
\end{equation}
that is, that $\hh$ represents the cohomology $H^1(S,\Ad)$ of the flat bundle $\so(\mathcal E)$. For $p=0$ this cohomology is zero. For $p=1$ the dimensions of $H^0$ and $H^2$ are two, by duality, and the Euler characteristic is zero. This gives $\dim H^1=4=\dim\hh$. The forms in $\hh$ are closed. If $\kappa_1dx+\kappa_2dy$ is exact, its products with $\kappa\,dx$ and $\kappa\,dy$ for $\kappa\in\zz$, formed with the Killing form, have the integral zero, and since the Killing form is non-degenerate on $\zz$, we get $\kappa_1=\kappa_2=0$.

By the implicit function theorem, applied to the gauge transformations orthogonal to $\mathfrak p$ and to~\eqref{eq:split}, there is a small gauge transformation $u$ that carries $D_0+c$ to $D_0+a+b$ with $a\in\hh$ and $b\in\im d_0^*$, all small in $C^{1,\delta}$. The curvature becomes $\mathcal F'=\Ad_u\mathcal F$. As $\zz$ is abelian and its elements are parallel, $[a,a]=0$. So
\begin{equation}\label{eq:Fprime}
\mathcal F'=d_0b+[a,b]+\tfrac12[b,b].
\end{equation}
On $\im d_0^*$ we have $\|b\|_{C^{1,\delta}}\le C\|d_0b\|_{C^{0,\delta}}$. Since $a$ and $b$ are small, \eqref{eq:Fprime} gives $\|b\|_{C^{1,\delta}}\le C\|\mathcal F'\|_{C^{0,\delta}}\le C\|\omega\|$, where $\|\omega\|$ is a norm on $\mathcal W$. For $\kappa\in\mathfrak p$ the integral of $\langle d_0b,\kappa\rangle$ is zero, where $\langle\cdot,\cdot\rangle$ is the invariant form on $\so(\mathcal E)$. Hence
\begin{equation}\label{eq:small}
\Bigl|\int_S\langle\mathcal F',\kappa\rangle\Bigr|\le C|\kappa|\bigl(\|a\|+\|b\|\bigr)\|b\|\le\eps|\kappa|\,\|\omega\|,
\end{equation}
where $\eps$ is as small as we want if the neighbourhood is small. The same estimate holds for $\mathcal F$ in place of $\mathcal F'$, because $u$ is close to the identity.

On the other hand, by~\eqref{eq:curv} $\langle\mathcal F,\kappa\rangle$ is, up to a constant factor and up to the small change of the identifications, the product of $\omega$ and of the tangential part of $\kappa(\nn)$. The complex structure $\ast$ of $\so(3,1)$ preserves $\mathfrak p$, and
\[
\kappa(\nn)^\top=\pm J\bigl((\ast\kappa)(\mathsf f)\bigr)^\top ,
\]
since $\ast$ is the Hodge operator of $\Lambda^2\R^{3,1}$ up to the sign, and it maps $\nn\wedge\xi$ to $\pm J\xi\wedge\mathsf f$. The tangential part of $(\ast\kappa)(\mathsf f)$ is that of the Killing field $\ast\kappa$. By Lemma~\ref{lem:coker} the linear forms $\omega\mapsto\int\langle\mathcal F,\kappa\rangle$ are therefore, up to small errors, the pairings of $\mathcal W$ with all elements of the cokernel of $\Psi$, and by the choice of $\mathcal W$
\[
\max_{|\kappa|=1}\Bigl|\int_S\langle\mathcal F,\kappa\rangle\Bigr|\ge c\|\omega\|
\]
with a constant $c>0$. For $\eps<c$ this contradicts~\eqref{eq:small} unless $\omega=0$.
\end{proof}

In the case $p=1$ the quadratic term $[a,a]$ in~\eqref{eq:Fprime} would be an obstruction. It vanishes because the centralizer of the holonomy is abelian.

\subsection{Openness}\label{sec:open}
\begin{lemma}\label{lem:nonel}
Let $\Gamma$ be non-elementary. For every component $S_l$ of $S$ the image of $\pi_1(S_l)$ in $\Gamma$ is non-elementary.
\end{lemma}
\begin{proof}
We compress $S_l$ in $\Mb$ as far as possible. If a component of the resulting surface is not a sphere, it is a closed incompressible surface. It is not a torus, since $\Gamma$ contains no subgroup $\Z^2$. Its fundamental group is then non-elementary, and a conjugate of it is contained in the image of $\pi_1(S_l)$. If all components are spheres, they bound balls, because $\Mb$ is irreducible. Then $\Mb$ is a handlebody with the boundary $S_l$, and the image is $\Gamma$.
\end{proof}

\begin{proposition}\label{prop:local}
The map $F$ is a local homeomorphism, and smooth paths in $\cH$ have locally smooth lifts.
\end{proposition}
\begin{proof}
Let $(g_*,X_*)\in\cG$ with the metric $h_*$ and the shape operators $B_{*l}$ on the components $S_l$ of genus $p_l$. Let $\cR_l$ be the set of the conjugacy classes of representations of $\pi_1(S_l)$ in $\Isom^+(\HH^3)$, and let $\rho_l$ be the restriction of the holonomy of $g_*$.

\emph{The set $\cR_l$ is a smooth manifold near $\rho_l$, with the tangent space $H^1(S_l,\Ad)$.} For $p_l\ge2$ the representation $\rho_l$ is non-elementary by Lemma~\ref{lem:nonel}. So $H^0(S_l,\Ad)=0$, by duality $H^2(S_l,\Ad)=0$, and $\dim\cR_l=12p_l-12$. If $\Mb$ is a solid torus, a representation near $\rho_l$ is given by a loxodromic image of the longitude and an image of the meridian in its centralizer. This is a manifold of dimension four. For the ball $\cR_l$ is a point.

By Proposition~\ref{prop:solutions} the holonomy $\rho_{B}$ is a smooth function of the solutions $(h,B)$ of~\eqref{eq:gc} near $(h_*,B_{*l})$. We consider the equations
\begin{equation}\label{eq:match}
\rho_{B_l}=g|_{\pi_1(S_l)}\in\cR_l\qquad\text{for all }l
\end{equation}
for given $h$ near $h_*$, where the unknowns are $g\in\CC$ near $g_*$ and solutions $B_l$ for $h|_{S_l}$ near $B_{*l}$.

\emph{The linearization with respect to the unknowns at $(g_*,B_*)$ is an isomorphism.} By~\ref{C1} and Lemma~\ref{lem:coker} the number of unknowns is $2\sum_l(6p_l-6)=\sum_l\dim\cR_l$ if $\Gamma$ is non-elementary, $2+2=4$ for the solid torus, and zero for the ball. We show that the linearization is injective. Let $v\in T_{g_*}\CC$ and $A_l\in\ker\Psi_l$ define the same classes in $H^1(S_l,\Ad)$. The variation $A_l$ of $B_l$ for fixed $h$ defines a variation of the equivariant immersion of the universal cover of $S_l$, whose cocycle differs from that of $v$ by a coboundary. We change the variation of the immersion by a Killing field of $\HH^3$, for each component separately, such that the cocycles agree. This changes neither $h$ nor $A_l$. The difference of the variation of the immersion and of that of the developing map of $\m_g$ in the direction $v$ is then an invariant vector field and defines a field $Z$ along the boundary. For the deformation $(v,Z)$ we have $\dot h=0$ and $\dot B=A_l$ on $S_l$. By Corollary~\ref{cor:rigid} $v=0$ and $A_l=0$.

By the implicit function theorem there are neighbourhoods such that~\eqref{eq:match} has for $h$ near $h_*$ in $C^{3,\delta}$ exactly one solution $(g,(B_l)_l)$, and it depends smoothly on $h$. If $h$ depends smoothly on parameters, so does the solution, in all variables.

\emph{From solutions to domains.} Given the solution for $h$, the equivariant immersions of the universal covers of the $S_l$ with the metric $h$, the shape operator $B_l$ and the holonomy $g|_{\pi_1(S_l)}$ induce an immersion $X$ of $S$ into $(M,\m_g)$. We normalize them such that they depend smoothly on $h$ and that $X=X_*$ for $h=h_*$. For elementary $\Gamma$ there is a choice of an isometry of $(M,\m_g)$ in this step. As the surface $S$ is compact, $X$ is an embedding if $h$ is close to $h_*$. It is close to $X_*$ in $C^2$, and $X(S)$ bounds a smooth strictly convex domain. We obtain $(g,X)\in\cG$ with $F(g,X)=h$. Here we use embeddings of the compact surface in $M$. If $S_l$ is compressible, the immersion of its universal cover in $\HH^3$ is not injective, and this is not needed.

Conversely every element of $\cG$ close to $(g_*,X_*)$ defines a solution of~\eqref{eq:match} close to $(g_*,B_*)$, and it is determined by this solution, since immersions with the same metric, shape operator and holonomy differ by an isometry that commutes with the holonomy. It follows that $F$ is injective near $(g_*,X_*)$ and open, and its local inverse is continuous.
\end{proof}

\subsection{Regularity of limits}\label{sec:regularity}
\begin{lemma}\label{lem:regular}
Let $(g_n,X_n)$ be smooth strictly convex marked domains with the boundary metrics $h_n$, suppose that $h_n\to h\in\cH$ smoothly, that $g_n\to g$ in $\CC$, and that the domains $N_n$ stay in a compact subset of $M$. After passing to a subsequence, $X_n$ converges smoothly to an embedding $X$, and $(g,X)\in\cG$.
\end{lemma}
\begin{proof}
For a subsequence the $N_n$ converge to a compact convex set $N_\infty$ in $(M,\m_g)$.

\emph{Step 1. $N_\infty$ has interior points.} Let $\Nt_n\to\Nt_\infty$ be the sets in the universal cover. If $\Nt_\infty$ is contained in a geodesic, then $N_n$ is contained in a thin tube around a segment or a closed geodesic. The projection to a convex set does not increase areas, so the area of $\partial N_n$ is at most that of the boundary of the tube, or of a neighbourhood of a segment, and it tends to zero. This is impossible, because it tends to $\area(h)>0$. Suppose that $\Nt_\infty$ is contained in a totally geodesic plane, but not in a geodesic. Near a point in its relative interior $\partial\Nt_n$ consists, in projective coordinates, of the graphs of a convex and of a concave function, and both converge uniformly to an affine function. By weak continuity their Monge--Amp\`ere measures tend to zero. But the densities of these measures are the products of $K_{h_n}+1$ and of positive functions that are bounded from below, a contradiction.

\emph{Step 2. Second derivatives.} Near every point of $\partial N_\infty$ the surfaces $\partial N_n$ are, in projective coordinates, graphs of convex functions $u_n$ over a fixed disc, with a common Lipschitz constant, that converge uniformly to a convex function $u$, and
\begin{equation}\label{eq:ma}
\det D^2u_n=(K_{h_n}+1)\,\Theta_n(y,u_n,Du_n)
\end{equation}
with smooth positive functions $\Theta_n$ that converge smoothly. The right side lies between two positive constants. In dimension two $u$ is therefore strictly convex~\cite{Ale42}, see~\cite[Remark~2.4]{Moo15}, and the moduli of strict convexity of the $u_n$ are controlled on smaller discs. By a theorem of Caffarelli~\cite{Caf91}, see~\cite[Thm.~2.14]{DF13}, the $u_n$ are bounded in $C^{1,\beta}$ for some $\beta>0$. The function $K_{h_n}+1$ on $\partial N_n$ satisfies a Lipschitz condition for the path metric, which is comparable to $|dy|$. The right side of~\eqref{eq:ma} is therefore bounded in a H\"older space, and by~\cite{Caf90b}, see~\cite[Thm.~2.19]{DF13}, applied to the sections of $u_n$, whose shape is controlled by the strict convexity, the $u_n$ are bounded in $C^{2,\beta}$ for some $\beta>0$.

\emph{Step 3. Higher derivatives.} Let $\Phi_n$ be the inverse of $X_n$ in the coordinate $y$. In isothermal coordinates for $h_n$, which can be chosen bounded with all derivatives, the components of $\Phi_n$ are harmonic functions for the metric of $\partial N_n$. This metric is bounded in $C^{1,\beta}$ in the coordinate $y$. By the Schauder estimates~\cite[Ch.~6]{GT01} $\Phi_n$ is bounded in $C^{2,\beta}$. We differentiate~\eqref{eq:ma} once and obtain linear elliptic equations for the first derivatives of $u_n$ with coefficients bounded in $C^{0,\beta}$. So $u_n$ is bounded in $C^{3,\beta}$, the metric in $C^{2,\beta}$ and $\Phi_n$ in $C^{3,\beta}$, and so on. Since $\Phi_n$ is an isometry, the derivatives of its inverse $X_n$ are bounded as well.

For a subsequence $X_n$ converges smoothly to an isometric immersion $X$ of $(S,h)$ with $\det B=K_h+1>0$ and $B\ge0$, and so $B>0$. Near every point of $\partial N_\infty$ the surface $\partial N_n$ is one graph. This shows that $X$ is a homeomorphism onto $\partial N_\infty$, and it is compatible with the marking, because $X_n\to X$ uniformly.
\end{proof}

\subsection{Properness}\label{sec:proper}
\begin{proposition}\label{prop:proper}
Let $(g_n,X_n)\in\cG$ and suppose that $F(g_n,X_n)=h_n$ converges to $h$ in $\cH$. Then a subsequence of $(g_n,X_n)$ converges in $\cG$.
\end{proposition}
We treat the three types of $M$ separately. For the ball the diameters of $N_n$ are bounded, since those of $h_n$ are. After isometries the $N_n$ are contained in a fixed ball, and Lemma~\ref{lem:regular} applies.

\begin{proof}[Proof for the solid torus]
Let $g_n=(l_n,\alpha_n)$, and let $\mu$ and $\lambda$ be the classes on $S$ of the meridian and of the longitude on which $\theta$ is constant in~\eqref{eq:torusmetric}. In the universal cover $\HH^3$ let $\vartheta=\theta+\alpha_nz$ be the angle around the axis $\{r=0\}$. The covering transformation $\gamma_n$ that corresponds to $\lambda$ translates by $l_n$ and increases $\vartheta$ by $\alpha_n$. The set $\Nt_n$ is closed, convex and invariant, and so it contains the axis. The axis is contained in the interior: a support plane at a point of the axis would contain the axis, and $\partial\Nt_n$ would contain a line, in contradiction to $B>0$.

\emph{The radius.} There is a number $L$ such that a closed curve in the class $\mu$ of length at most $L$ passes through every point of $S$, for all $n$. In $\HH^3$ it is a closed curve that winds once around the axis. If its initial point has the distance $R>L$ from the axis, its length is at least $2\pi\sinh(R-L)$. So $\Nt_n$ is contained in the tube of a radius $R_0$ around the axis that does not depend on $n$.

\emph{The length.} A curve in the class $\lambda$ has at least the length $l_n$, and $l_n$ is bounded from above. The nearest point projection to $\Nt_n$ maps the boundary of the tube onto $\partial\Nt_n$ and does not increase distances. Hence $\area(h_n)\le2\pi l_n\sinh R_0\cosh R_0$, and $l_n$ is bounded from below by a positive constant.

\emph{The twist.} Let $\alpha_n=2\pi k_n+\alpha_n'$ with $k_n\in\Z$ and $0\le\alpha_n'<2\pi$. Let $\tilde x\in\partial\Nt_n$, and let $y$ be the point at which the exterior normal ray at $\tilde x$ meets the boundary of the tube of radius $R_0+1$. We join $y$ to $\gamma_ny$ on this boundary by a curve $q$ of bounded length along which $\vartheta$ increases by $\alpha_n'$. The projection $q'$ of $q$ to $\partial\Nt_n$ joins $\tilde x$ to $\gamma_n\tilde x$, and its length is bounded by a constant $C$. The segments between the points of $q$ and their projections do not meet the interior of $\Nt_n$, and in particular not the axis. So $q$ and $q'$ define homotopic closed curves in the complement of the axis in $M$, whose fundamental group is that of $S$. Along a curve in the class $\lambda+k\mu$ the function $\vartheta$ increases by $\alpha_n+2\pi k$. The class of $q'$ is therefore $\lambda-k_n\mu$. Since $h_n\to h$, only finitely many classes on $S$ contain for some $n$ a curve whose length for $h_n$ is at most $C$. Therefore $k_n$ is bounded.

For a subsequence $g_n$ converges in $(0,\infty)\times\R$. The domains stay in a compact set after isometries generated by $\partial_\theta$ and $\partial_z$, and Lemma~\ref{lem:regular} applies.
\end{proof}

\begin{proof}[Proof for non-elementary $\Gamma$]
Steps~1 to~3 follow~\cite[Lemma~5.2 and Propositions~5.3 and~5.4]{TomV}, where manifolds with singular lines are treated; only the end of Step~1 is different.

Let $\rho_n$ be the holonomy of $g_n$, a representation of $\Gamma=\pi_1(M)$, and let $\Nt_n\subset\HH^3$ be the preimage of $N_n$. For every component $S_l$ we fix a base point and a finite set of generators of $\pi_1(S_l)$, and let $P_l\subset\Gamma$ be the image of $\pi_1(S_l)$, defined up to conjugation. Since $h_n\to h$, there are points $q_l^n\in\partial\Nt_n$ over the base points that are moved by the generators of $P_l$ by at most a constant $C$.

\emph{Step 1. Two distant points.} Let $\Gamma_0\subset\Gamma$ be a finite set that generates a non-elementary group, let $x_n,y_n\in\Nt_n$ with $L_n=d(x_n,y_n)\to\infty$, and let $\eps_n\to0$. We claim that it is impossible that all elements of $\Gamma_0$ move both $x_n$ and $y_n$ by at most $\eps_nL_n$. Suppose the contrary, and let $c\colon[0,L_n]\to\HH^3$ be the segment from $x_n$ to $y_n$. For $u\in\Gamma_0$ the endpoints of $u(c)$ have a distance of at most $\eps_nL_n$ from those of $c$. On the middle third of the parameters $d(u(c(t)),c(t+s_u))\le Ce^{-L_n/5}$ with a number $s_u$, $|s_u|\le\eps_nL_n+1$. For products of a fixed number of elements the numbers $s_u$ are added, and for commutators they cancel. A fixed commutator of such products therefore moves the points of the middle of $c$ by at most $C'e^{-L_n/5}$. The commutator subgroup of the group generated by $\Gamma_0$ is non-elementary, and it contains two elements that generate a non-elementary group. For large $n$ their displacement at a point is smaller than the Margulis constant, and the discrete group generated by them is virtually abelian. This is a contradiction.

\emph{Step 2. Bounded displacement.} Let $\Gamma_1$ be a finite set of generators of $\Gamma$ and $\delta_n(x)=\max_{u\in\Gamma_1}d(\rho_n(u)x,x)$ for $x\in\Nt_n$. We claim that $\ell_n=\inf\delta_n$ is bounded. Otherwise we may assume that $\ell_n\to\infty$. We choose $x_n\in\Nt_n$ with $\delta_n(x_n)\le\ell_n+1$ and a non-principal ultrafilter on $\mathbb N$. The ultralimit $\mathcal T'$ of the spaces $(\Nt_n,\ell_n^{-1}d,x_n)$ is an $\R$-tree with an isometric action of $\Gamma$. No point is fixed by $\Gamma$, because it would be represented by points $z_n$ with $\delta_n(z_n)/\ell_n\to0$ along the ultrafilter.

By Step~1 a finitely generated subgroup that fixes a non-trivial arc is not non-elementary, and so it is trivial or infinite cyclic. The stabilizer of an arc is therefore locally cyclic. It is an elementary subgroup of the discrete group $\Gamma$, and hence it is trivial or infinite cyclic.

Each group $P_l$ fixes a point of $\mathcal T'$. If $d(x_n,q_l^n)/\ell_n$ is bounded along the ultrafilter, the points $q_l^n$ represent such a point. Otherwise $d(x_n,q_l^n)/\ell_n\to\infty$ along the ultrafilter. The generators of $P_l$ move $q_l^n$ by at most $C$ and $x_n$ by at most $C'\ell_n$. As $P_l$ is non-elementary by Lemma~\ref{lem:nonel}, this contradicts Step~1.

Let $\mathcal T\subset\mathcal T'$ be the minimal invariant subtree. The groups $P_l$ have fixed points in $\mathcal T$, by projection. The tree is not a line, since $\Gamma$ is not virtually solvable. The stabilizers of arcs are finitely generated and satisfy the ascending chain condition, because an abelian subgroup of $\Gamma$ is contained in a maximal cyclic one, and an infinite cyclic subgroup of $\Gamma$ is not conjugate to a proper subgroup of itself, since the translation lengths are preserved. By a theorem of Guirardel~\cite[Sec.~5, Cor.~5.2]{Gui08} $\Gamma$ splits as an amalgamated product or as an HNN extension over an extension of a cyclic group by the stabilizer of an arc, such that every $P_l$ is conjugate into a vertex group. This edge group is solvable, and so it is trivial or infinite cyclic. Let $\mathcal T_1$ be the simplicial tree of the splitting. We choose a $\Gamma$-equivariant map from the universal cover of $\Mb$ to $\mathcal T_1$ that maps every lift of $S_l$ to a vertex fixed by its stabilizer and that is transversal to the midpoints of the edges. The preimage of the midpoints defines a closed two-sided surface in the interior of $\Mb$. By a standard argument, see~\cite[Prop.~2.3.1 and its proof]{CS83}, the map can be changed in the interior such that every component of this surface is incompressible and none is a sphere. The fundamental group of a component is then the group of a closed surface of positive genus and is contained in a cyclic group, which is impossible. We conclude that the surface is empty, the image of the map is contained in the open star of a vertex, and $\Gamma$ fixes this vertex, a contradiction.

\emph{Step 3. Bounded diameter.} By Step~2 there are $x_n\in\Nt_n$ with $\delta_n(x_n)\le C$. By Step~1, applied to $P_l$, the distances $d(x_n,q_l^n)$ are bounded. We choose a triangulation of $\Mb$ and map its universal cover equivariantly to $\Nt_n$: on the preimage of $S$ by the lift of $X_n$, on the interior vertices to the orbit of $x_n$, and on the other simplices by geodesic cones, in the order of the dimension. The simplices have images of bounded diameter. The induced map $\Mb\to N_n$ is a homeomorphism on the boundary, so it has degree one and is onto. Therefore $\diam N_n\le C$.

\emph{Step 4. The limit.} After conjugation $x_n$ is a fixed point $x$ of $\HH^3$. For a subsequence the representations $\rho_n$ converge to a representation $\rho$, which is discrete and faithful, because $\Gamma$ is non-elementary, see~\cite{Kap01}, and the sets $\Nt_n$ converge to a closed convex set $\Nt_\infty$, which is invariant under $\rho(\Gamma)$ and has a compact quotient by Step~3. The proof of Lemma~\ref{lem:regular} is local, and it shows that $\Nt_\infty$ has interior points and a smooth strictly convex boundary, and that the maps $X_n$ converge smoothly to an isometric map $X_\infty$ of $(S,h)$ onto the boundary of $N_\infty=\Nt_\infty/\rho(\Gamma)$. So $E_\infty=\HH^3/\rho(\Gamma)$ is convex co-compact. For large $n$ there are diffeomorphisms $j_n\colon N_n\to N_\infty$, almost isometric, with $j_n\circ X_n=X_\infty$. Let $\varphi_n\colon\Mb\to N_n$ be homeomorphisms with $\varphi_n=X_n$ on $S$ that represent the marking. The homeomorphisms $j_n\circ\varphi_n\colon\Mb\to N_\infty$ all extend $X_\infty$. By Lemma~\ref{lem:isotopy} they are isotopic relative to $S$, and they define one marking of $E_\infty$. We extend $j_n^{-1}$ by the exterior normal rays to homeomorphisms $\Eb_\infty\to\Eb_n$, where $E_n=\HH^3/\rho_n(\Gamma)$. Their lifts to the domain of discontinuity tend to the identity on compact subsets, since the boundaries of the domains converge smoothly. By Lemma~\ref{lem:nearby}(a) they can be used in place of the maps $k_{\rho_n}$, and the marked structures converge in $\CC$. With this marking $(g_n,X_n)$ converges to the class of $X_\infty$ in $\cG$.
\end{proof}

\subsection{Connectedness}\label{sec:connected}
\begin{proposition}\label{prop:connected}
The space $\cG$ is connected and not empty.
\end{proposition}
\begin{proof}
Let $\Diff_0(S)$ be the identity component of the group of diffeomorphisms of $S$, which acts on $\cG$ by $(g,X)\mapsto(g,X\circ\psi)$, and let $\cG'=\cG/\Diff_0(S)$. Since $X$ is determined by its image up to $\Diff_0(S)$, an element of $\cG'$ is a marked structure with a domain $N$. The map $\cG\to\cG'$ is open, and its fibres are orbits of a connected group. It is therefore sufficient to show that $\cG'$ is connected. Let $\pi\colon\cG'\to\CC$ be the projection.

\emph{Step 1. The fibres of $\pi$ are connected and not empty.} For $g\in\CC$ the parallel domains of the convex core, or of a point or a closed geodesic if $\Gamma$ is elementary, can be approximated by smooth strictly convex domains, as in Section~\ref{sec:approx}. Let $N$ and $N'$ be smooth strictly convex domains in $(M,\m_g)$, and let $d$ and $d'$ be the distances from them. The parallel domains $\{d\le r\}$ are smooth and strictly convex for $r\ge0$. Outside $N$ the function $d$ is smooth with $|\nabla d|=1$, and its Hessian is positive on the orthogonal complement of the gradient. The Hessian of $\cosh d$ is therefore positive definite there. Let $c$ be larger than $\cosh d'$ on $N$ and than $\cosh d$ on $N'$, and let
\[
N_t=\{(1-t)\cosh d+t\cosh d'\le c\},\qquad0\le t\le1 .
\]
The function on the left is convex on $M$ and proper, and on $N\cup N'$ it is smaller than $c$, since $c>1$. Hence on $\partial N_t$ both distances are positive, and the function is smooth there with a positive definite Hessian. The gradient is not zero, because the minimum is smaller than $c$. Thus the $N_t$ are smooth strictly convex domains that depend continuously on $t$. For $t=0$ and $t=1$ they are parallel domains of $N$ and $N'$. The markings are determined by the product structure of the complements.

\emph{Step 2. $\CC$ is connected.} For elementary $\Gamma$ this is clear. Let $\Gamma$ be non-elementary, and let $(E,\varphi)$ and $(E',\varphi')$ be marked structures. After an isotopy the homeomorphism $\varphi'\circ\varphi^{-1}\colon\Eb\to\Eb'$ is a diffeomorphism near the boundary, and its restriction to $E$ lifts to a quasi-isometry of $\HH^3$. This lift extends to a quasiconformal map $\omega$ of the sphere at infinity that conjugates the holonomies. Its Beltrami coefficient $\mu$ is zero almost everywhere on the limit set, which has measure zero~\cite{Ahl66}. For $0\le t\le1$ let $\omega_t$ be the solution of the Beltrami equation with the coefficient $t\mu$ that fixes three given points~\cite{AB60}. It conjugates the holonomy $\rho$ of $E$ to that of a convex co-compact manifold $E_t$, which depends continuously on $t$, and it induces homeomorphisms $\bar\omega_t\colon\partial\Eb\to\partial\Eb_t$. Let $I$ be the set of the numbers $t\in[0,1]$ for which $\bar\omega_t\circ\varphi|_S$ is isotopic to the restriction of a homeomorphism $\varphi_t\colon\Mb\to\Eb_t$. For $t_0\in[0,1]$ and $t$ near $t_0$ let $k_t\colon\Eb_{t_0}\to\Eb_t$ be the homeomorphisms constructed in Section~\ref{sec:cc} for the holonomy of $E_t$, which is close to that of $E_{t_0}$. The lifts of $k_t$ to the domain of discontinuity of $E_{t_0}$ and the maps $\omega_t\circ\omega_{t_0}^{-1}$ both tend to the identity for $t\to t_0$, uniformly on a compact set that contains a fundamental domain, and both are equivariant with respect to the holonomies. So the homeomorphism $(\bar\omega_t\circ\bar\omega_{t_0}^{-1})^{-1}\circ k_t$ of the closed surface $\partial\Eb_{t_0}$ is close to the identity, and hence isotopic to it. If $\varphi_{t_0}$ exists, we can take $\varphi_t=k_t\circ\varphi_{t_0}$, and if $\varphi_t$ exists for some $t$ close to $t_0$, we can take $\varphi_{t_0}=k_t^{-1}\circ\varphi_t$. It follows that $I$ is open and closed, and since $0\in I$, we have $I=[0,1]$. By Lemma~\ref{lem:isotopy} $\varphi_t$ is unique up to isotopy. By the definition of the topology $(E_t,\varphi_t)$ is a continuous path in $\CC$ that begins with $(E,\varphi)$. For $t=1$ the maps $\omega_1$ and $\omega$ have the same Beltrami coefficient and differ by a M\"obius transformation, which induces an isometry $E_1\to E'$. The restrictions of $\varphi_1$ and $\varphi'$ to $S$ then agree up to this isometry and an isotopy, and by Lemma~\ref{lem:isotopy}, applied after an isotopy in a collar of the boundary, $(E_1,\varphi_1)$ and $(E',\varphi')$ are equivalent.

\emph{Step 3.} The map $\pi$ is open, because a smooth strictly convex compact domain for $\m_g$ is strictly convex also for $\m_{g'}$ if $g'$ is close to $g$. If $\cG'$ were the union of two disjoint non-empty open sets, every fibre of $\pi$ would be contained in one of them. Their images would be disjoint non-empty open sets with the union $\CC$, a contradiction.
\end{proof}

The argument in Step~2 is needed because for compressible boundary the map from $\CC$ to the space of holonomies is in general not injective. A path of holonomies with the correct endpoints might end at a marking that differs by twists along discs.

\begin{lemma}\label{lem:simply}
The space $\cH$ is connected and simply connected.
\end{lemma}
\begin{proof}
Let $h_y$ be a continuous family of metrics in $\cH$ with $y$ in a compact space, and let $h_*$ be a fixed metric on $S$. The curvatures of the metrics $(1-\tau)h_y+\tau h_*$, $\tau\in[0,1]$, are bounded from below by a constant $-c_0<0$. If $c\ge1$, the metrics $ch_y$ have curvature larger than $-1$. We first deform $h_y$ to $c_1h_y$ with $c_1>\max(1,c_0)$ by increasing the factor, and then to $c_1h_*$ by the linear family, multiplied by $c_1$. All these metrics are in $\cH$. Every such family can therefore be contracted in $\cH$. The proof of~\cite[Lemma~8.1]{Sch06} is similar.
\end{proof}

\subsection{End of the proof}\label{sec:covering}
\begin{proof}[Proof of Theorem~\ref{thm:F}]
The spaces $\cG$ and $\cH$ satisfy the first axiom of countability, and $\cH$ is a Hausdorff space. The same is true for $\cG$: if $X_n\to X$ and $a_n\circ X_n\to X'$ with isometries $a_n\colon(M,\m_{g_n})\to(M,\m_{g_n})$ that induce the identity of $\CC$, then a subsequence of $a_n$ converges, since the $a_n$ map points of a compact set to points of a compact set, and $X'=a\circ X$ for the limit $a$. We show that $F$ is a covering of its image. By Propositions~\ref{prop:local} and~\ref{prop:proper} the fibre over $h\in\cH$ is discrete and compact, so it is a finite set $\{x_1,\dots,x_k\}$. Let $U_1,\dots,U_k$ be disjoint neighbourhoods of these points that are mapped homeomorphically onto open sets. There is a neighbourhood $U$ of $h$ with $F^{-1}(U)\subset U_1\cup\dots\cup U_k$; otherwise there would be a sequence $y_n\notin\bigcup U_i$ with $F(y_n)\to h$, and by Proposition~\ref{prop:proper} a subsequence would converge to a point of the fibre. For $U\subset\bigcap F(U_i)$ the preimage of $U$ is the disjoint union of $k$ copies of $U$. The number $k$ is locally constant, also if it is zero, and since $\cH$ is connected and $\cG\ne\emptyset$, the map $F$ is a covering of $\cH$. Since $\cG$ is connected and $\cH$ is simply connected and locally path connected, $F$ is a homeomorphism.

A smooth path in $\cH$ has a continuous lift, which is locally represented by smooth paths by Proposition~\ref{prop:local}. The representatives on overlapping intervals differ by isometries that depend smoothly on the parameter, and they can be combined to one smooth path.
\end{proof}
\space
\section{Domains close to a given domain}\label{sec:base}

\subsection{Neighbourhoods}\label{sec:nbhd}
We begin with the proof of Theorem~\ref{thm:marked}. Let $h$ be a metric on $S$ and let $(g_0,X_0)$ and $(g_1,X_1)$ be marked domains that realize $h$, with the domains $N_0$ and $N_1$. In this section we use only the first one. We first choose the compact domain in~\ref{C2}, on whose interior the metrics $\m_g$ depend smoothly on $g$, such that its interior contains all points at a distance at most two from $N_0$. The metrics $\m_g$ are then fixed. We fix a norm on the tangent spaces of $\CC$ near $g_0$ and a chart, and we write $|g-g_0|$ for the distance in this chart. The distance $d$ in $M$ is that of $\m_{g_0}$. For $\delta>0$ let $\U_\delta$ be the set of all marked domains $(g,X)$ with smooth strictly convex boundary such that
\[
|g-g_0|\le\delta,\qquad\sup_Sd(X,X_0)\le\delta .
\]
Let $\bar B(p,2r_0)$ be a ball in the interior of $N_0$. If $\delta$ is small and $(g,X)\in\U_\delta$ has the domain $N$, then $X$ is homotopic to $X_0$ in the complement of the ball $B(p,r_0)$. So $X(S)$ separates $p$ from the ends of $M$, and $B(p,r_0)\subset N$. The diameter of $N$ is bounded, and in the universal cover the points of $\Nt$ have bounded distance from the preimage of $B(p,r_0)$. If $\delta\le1$, then $N$ is contained in the set of the points at a distance at most one from $N_0$, because every point outside this set can be joined to an end of $M$ in its complement. We fix a number $\delta\le1$ for which all this is true and for which the set $\{|g-g_0|\le\delta\}$ is compact in the chart. It depends only on $(g_0,X_0)$.

\subsection{Uniform constants}\label{sec:uniform}
For $x\in\Nt$ let $A(x)=\Nt\cap\bar B(x,1)$, a compact convex body. It contains a ball whose radius $r_1>0$ does not depend on $x$ and $(g,X)\in\U_\delta$, because $\Nt$ contains the convex hull of $x$ and of a ball of radius $r_0/2$ at a bounded distance. We take a maximal set of points in $N$ with mutual distances at least $\frac14$. The images of the sets $A(x)$ for these points $x$, and already the sets $\Nt\cap\bar B(x,\frac12)$, cover $N$. Their number is bounded.

\begin{lemma}\label{lem:uniform}
There is a constant $C$ such that for all $(g,X)\in\U_\delta$ and $x\in\Nt$ the following inequalities hold on $A=A(x)$ for the metric $\m_g$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\displaystyle\int_{\partial A}|u|\,da\le C\int_A(|u|+|du|)\,dv$ for all functions $u\in W^{1,1}(A)$.
\item $\displaystyle\int_{A_\tau}|u|^2dv\le C\tau\int_A(|u|^2+|du|^2)\,dv$ for all $u\in H^1(A)$ and $0<\tau\le\frac12$, where $A_\tau$ is the set of the points of $A$ at a distance less than $\tau$ from $\partial A$.
\item $\displaystyle\int_A|DV|^2dv\le C\int_A\bigl(|\Lie_V\m_g|^2+|V|^2\bigr)dv$ for all vector fields $V\in H^1(A)$.
\end{enumerate}
\end{lemma}
\begin{proof}
In the projective model centred at the centre of the ball of radius $r_1$ in $A$, the set $A$ is a Euclidean convex body with $\{|y|\le r_1'\}\subset A\subset\{|y|\le R'\}$, and the metrics $\m_g$ are uniformly comparable to the Euclidean metric and bounded together with their derivatives. It is sufficient to prove (a) and (b) for the Euclidean metric.

(a) The field $Y(y)=y$ satisfies $\langle Y,\nn\rangle\ge r_1'$ on $\partial A$. So $r_1'\int_{\partial A}|u|\,da\le\int_A\dvg(|u|Y)\,dy\le\int_A(3|u|+R'|du|)\,dy$.

(b) Let $q$ be the gauge function of $A$. If $\tau$ is small, $A_\tau\subset\{q\ge1-C'\tau\}$; for larger $\tau$ there is nothing to prove. On a ray from the origin let $u(b)$ be the value of $u$ at the point with $q=b$. For $1-C'\tau\le b\le1$ and $\frac14\le b'\le\frac12$ we have $|u(b)|^2\le2|u(b')|^2+C\int_{1/4}^1|\partial_bu|^2db$. We take the mean over $b'$ and integrate over $b$ and over the rays.

(c) The set $A$ is star-shaped with respect to a ball, with a bounded quotient of the outer and the inner radius. By~\cite[Thm.~10.1 and Lemma~10.2]{LM11} there is for every vector field $u\in H^1(A,\R^3)$ a skew-symmetric matrix $J_0$ with
\[
\int_A|du-J_0|^2dy\le C\int_A|\sym du|^2dy ,
\]
where $C$ depends only on $r_1'$ and $R'$. By the inequality of Poincar\'e for the convex set $A$ there is $b_0\in\R^3$ with $\|u-J_0y-b_0\|_{L^2}\le C\|\sym du\|_{L^2}$. Since $A$ contains a fixed ball, $|J_0|\le C\|J_0y+b_0\|_{L^2}\le C(\|u\|_{L^2}+\|\sym du\|_{L^2})$. This gives $\|du\|_{L^2}\le C(\|\sym du\|_{L^2}+\|u\|_{L^2})$. We apply it to the components of the $1$-form that is dual to $V$ with respect to $\m_g$. Twice the symmetric part of its derivative differs from $\Lie_V\m_g$ by terms of order zero, and (c) follows.
\end{proof}

\begin{lemma}\label{lem:control}
There is a constant $C_1$, which depends only on $(g_0,X_0)$ and $\delta$, such that
\begin{equation}\label{eq:control}
|v|+\|V\|_{H^1(N)}+\int_{\partial N}|V|\,da\le C_1\|\dot\m(v)+\Lie_V\m_g\|_{L^2(N)}
\end{equation}
for all $(g,X)\in\U_\delta$, $v\in T_g\CC$ and all $V\in H^1(N)$ that are orthogonal to $\zz(g)$ in $L^2(N)$.
\end{lemma}
A similar statement for the convex core and non-elementary $\Gamma$ is~\cite[Lemma~4.2]{DS26}.
\begin{proof}
The third term on the left is bounded by the second one by Lemma~\ref{lem:uniform}(a), and by (c)
\begin{equation}\label{eq:korn}
\|DV\|_{L^2(N)}\le C\bigl(\|\Lie_V\m_g\|_{L^2(N)}+\|V\|_{L^2(N)}\bigr).
\end{equation}
If the lemma is false, there are $(g_n,X_n)\in\U_\delta$ with the domains $N_n$, vectors $v_n$ and fields $V_n$ with $|v_n|+\|V_n\|_{H^1(N_n)}=1$ for which the right side of~\eqref{eq:control} without the factor $C_1$ tends to zero. For a subsequence $g_n\to g$, $v_n\to v$, and $N_n$ converges to a compact convex set $N'$ that contains $B(p,r_0)$. Moreover $V_n$ converges to a field $V$ on the interior of $N'$, weakly in $H^1$ and strongly in $L^2$ on compact subsets. By Lemma~\ref{lem:uniform}(b) the norms of $V_n$ in $L^2$ near $\partial N_n$ are uniformly small. So $\|V_n\|_{L^2(N_n)}\to\|V\|_{L^2(N')}$, and $V$ is orthogonal to $\zz(g)$. In the interior of $N'$ we have $\dot\m(v)+\Lie_V\m_g=0$. By~\ref{C2} $v=0$. Hence $V$ is a Killing field, and it is zero because it is orthogonal to $\zz(g)$. It follows that $v_n\to0$, $\|V_n\|_{L^2}\to0$, and by~\eqref{eq:korn} $\|V_n\|_{H^1}\to0$, a contradiction.
\end{proof}

\subsection{The velocity of the boundary}\label{sec:velocity}
Let $(g_t,X_t)$ be a path of smooth strictly convex marked domains that is continuous and smooth on finitely many closed intervals, which we call legs. On every leg let $V_t$ be the field of Proposition~\ref{prop:identity} for $v=\dot g$ and $Z=\dot X$, let $f$ be the corresponding function, and let $Q_t$ be the energy.

\emph{A moving frame.} If $\Gamma$ is elementary, we may change $X_t$ by isometries of $(M,\m_{g_t})$. Let $k_t\in\zz$ be the orthogonal projection of $V_t$ to $\zz$ in $L^2(N_t)$. For the ball, and for the solid torus with the metrics~\eqref{eq:torusmetric}, the identity component of the group of isometries does not depend on $t$. There is a continuous path $a_t$ in this group, smooth on each leg, with $a_t=\id$ at the beginning, such that $a_t\circ X_t$ has the velocity $(a_t)_*(\dot X_t-k_t)$. The metrics $h_t$, the shape operators, $f$ and $Q_t$ do not change, and $V_t$ is replaced by the image of $V_t-k_t$. Therefore we may assume that $V_t$ is orthogonal to $\zz$ in $L^2(N_t)$ at each time. For non-elementary $\Gamma$ this is no condition.

Since $\dot X=V-f\nn$ and $\|\dot\m(v)+\Lie_V\m_g\|^2_{L^2(N_t)}\le Q_t$, Lemma~\ref{lem:control} gives for $(g_t,X_t)\in\U_\delta$
\begin{equation}\label{eq:velocity}
|\dot g_t|+\int_S|\dot X_t|\,da_t\le C_1Q_t^{1/2}+\int_S|f|\,da_t .
\end{equation}
Here $\dot g_t\in T_{g_t}\CC$ is the velocity of $g_t$ and not the tensor of Proposition~\ref{prop:identity}. If $K_e\ge\tau>0$ on $\partial N_t$, then $H\ge2\sqrt{\det B}\ge2\sqrt\tau$, and by the inequality of Cauchy and Schwarz
\begin{equation}\label{eq:normal}
\int_S|f|\,da_t\le\Bigl(\int_S4Hf^2da_t\Bigr)^{1/2}\Bigl(\int_S\frac{da_t}{4H}\Bigr)^{1/2}\le\Bigl(\frac{\area(h_t)}8\Bigr)^{1/2}\tau^{-1/4}\,Q_t^{1/2}.
\end{equation}

\subsection{Approximation by smooth domains}\label{sec:approx}
Let $i\in\{0,1\}$. The parallel domain of $N_i$ at the distance $1/j$ has a boundary of class $C^{1,1}$, and its shape operator is at least $\tanh(1/j)$ almost everywhere, because at each boundary point it contains a ball of radius $1/j$ and is contained in the parallel domain of a half-space at the distance $1/j$, both of which touch the boundary at this point. In projective coordinates it is locally the graph of a convex function of class $C^{1,1}$ whose Hessian is bounded from below by a positive constant. We mollify these functions and combine them by a partition of unity. The error of the second derivatives that comes from the derivatives of the partition of unity tends to zero with the parameter of the mollification. In this way we obtain smooth strictly convex domains $N_i^j$ in $(M,\m_{g_i})$ that converge to $N_i$.

There is a smooth vector field in a neighbourhood of $\partial N_i$ that is transversal to the boundaries of all convex sets close to $N_i$, because these sets are uniformly Lipschitz. Its flow lines define homeomorphisms from $\partial N_i$ to $\partial N_i^j$ that converge uniformly to the identity. We fix a smooth structure on $S$. Every homeomorphism between closed smooth surfaces is a uniform limit of diffeomorphisms, see~\cite[Thm.~B and the following remark]{Hat13}. So there are diffeomorphisms $X_i^j\colon S\to\partial N_i^j$ that are compatible with the marking and converge uniformly to $X_i$. Let $h_i^j$ be the induced smooth metric on $S$, whose curvature is larger than $-1$.

\begin{lemma}\label{lem:approx}
For $j\to\infty$ the distance functions of $h_i^j$ converge to that of $h$ uniformly on $S\times S$, for $i=0,1$. The measures $\nu_{h_i^j}$ and the area measures of $h_i^j$ converge weakly to $\nu_h$ and to the area measure $da_h$. Moreover $\nu_h(\{x\})<2\pi$ for all $x\in S$.
\end{lemma}
\begin{proof}
Let $\tilde x\in\partial\Nt_i$. A curve in $\partial\Nt_i$ of length less than one that begins at a point near $\tilde x$ stays in the ball of radius two around $\tilde x$. So the distances smaller than one in $\partial\Nt_i$ near $\tilde x$ are those in the boundary of the compact convex body $\Nt_i\cap\bar B(\tilde x,3)$, and the same holds for $N_i^j$. These bodies converge. If compact convex bodies with interior points in $\HH^3$ converge to such a body, the path distances of converging pairs of boundary points converge~\cite[Thm.~1.31]{Slutskiy18}; the result is due to Alexandrov. By compactness the convergence of the short distances is uniform on $S$. For a path metric on a compact surface every shortest curve can be divided into a bounded number of short pieces, and the first statement follows.

The boundary of a convex set in $\HH^3$ has curvature at least $-1$ in the sense of Alexandrov~\cite{AKP08}. If metrics of bounded curvature on a closed surface converge uniformly to a metric of bounded curvature, their curvature measures and their area measures converge weakly~\cite[Thm.~A.2]{Ric18}; this is a theorem of Alexandrov and Zalgaller~\cite{AZ67}. The curvature measure of $h$ has at $x$ the mass $2\pi-\Theta(x)$, where $\Theta(x)>0$ is the total angle, see~\cite[Remark~A.5]{Ric18}, and points have no area.
\end{proof}
\space
\section{Conformal factors}\label{sec:potential}

In this section we consider each component of $S$ separately and denote it by $S$. Let $\kappa_0\in\{-1,0,1\}$ be the sign of its Euler characteristic. On $S$ we fix a smooth finite dimensional family of metrics $\sg$ of curvature $\kappa_0$, called \emph{model metrics}, of area one if $\kappa_0=0$, that represent all points of the Teichm\"uller space near a given one; for the sphere this is one round metric. We use only metrics $\sg$ in a compact part of such a family. Let $\Delta_\sg$ and $\das$ be the Laplace operator and the area element, and let $\Bs_r(x)$ be the ball of radius $r$ for $\sg$.

\subsection{Estimates}\label{sec:estimates}
Let $0\le T\le\frac12$ and let $\mu$ be a non-negative smooth function on $S$. We also denote by $\mu$ the measure $\mu\,\das$. We consider the equation
\begin{equation}\label{eq:conf}
\Delta_\sg u=(1-T)e^{2u}+\kappa_0-\mu .
\end{equation}
It says that the metric $e^{2u}\sg$ with the curvature $K$ and the area element $da=e^{2u}\das$ satisfies
\begin{equation}\label{eq:mu}
\mu\,\das=(K+1-T)\,da,\qquad\text{that is,}\quad K_e=T+e^{-2u}\mu .
\end{equation}
We suppose that there are constants $A>0$, $\varrho>0$ and $\eta\in(0,2\pi)$ with
\begin{equation}\label{eq:hyp}
\mu(S)\le A,\qquad A^{-1}\le\area(e^{2u}\sg)\le A,\qquad\mu(\Bs_\varrho(x))\le2\pi-\eta\ \text{ for all }x\in S .
\end{equation}
Let $\varepsilon_0=\eta/2\pi\in(0,1)$. The constants in this section depend only on $A$, $\varrho$, $\eta$ and the family of model metrics, and not on $T$.

\begin{lemma}\label{lem:conf}
Suppose that~\eqref{eq:conf} and~\eqref{eq:hyp} hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The function $e^{2u}$ is bounded in $L^{q}(S)$ for some $q>1$, and $|du|$ is bounded in $L^p(S)$ for every $p<2$.
\item For small $r$ the ball $\Bs_r(x)$ has at most the diameter $Cr^{\varepsilon_0}$ for the metric $e^{2u}\sg$.
\item We have $u\ge-C$.
\item If $e^{2u}\sg$ is the metric on a component of the boundary of a smooth strictly convex compact domain in a complete hyperbolic $3$-manifold, then the measure $m=H\,da$ satisfies
\begin{equation}\label{eq:growth}
m(S)\le C,\qquad m(\Bs_r(x))\le Cr^{\varepsilon_0}\ \text{ for all $x$ and small }r .
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
Let $G$ be the Green function of $-\Delta_\sg$ whose integrals are zero. We have $|G(x,y)+\frac1{2\pi}\log d_\sg(x,y)|\le C$ for nearby points and $|d_xG|\le C/d_\sg$, uniformly for the family. Let $\bar u$ be the mean of $u$ with respect to $\das$. Since the integral of the right side of~\eqref{eq:conf} is zero,
\begin{equation}\label{eq:green}
u=\bar u+G\mu-(1-T)Ge^{2u},\qquad(G\mu)(x)=\int G(x,y)\,d\mu(y),
\end{equation}
where $Ge^{2u}$ is defined in the same way. By Jensen's inequality and~\eqref{eq:hyp} $\bar u\le C$.

(a), (b) Since $G\ge-C$, we have $u\le\bar u+C+G\mu$. For $x$ in a ball $\Bs_{\varrho/2}(x_0)$ the part of $\mu$ outside $\Bs_\varrho(x_0)$ contributes a bounded term. Let $\mu_0$ be the restriction of $\mu$ to $\Bs_\varrho(x_0)$ and $b$ its mass. If $b>0$, then by Jensen's inequality
\begin{equation}\label{eq:jensen}
e^{u(x)-\bar u}\le C\exp\Bigl(\frac1{2\pi}\int\log\frac{C}{d_\sg(x,y)}\,d\mu_0(y)\Bigr)\le C\int d_\sg(x,y)^{-b/2\pi}\,\frac{d\mu_0(y)}b,\qquad\frac b{2\pi}\le1-\varepsilon_0 ,
\end{equation}
and for $b=0$ the left side is bounded. The integral of $d_\sg(x,y)^{-2q(1-\varepsilon_0)}$ over $x$ is bounded uniformly in $y$ if $q(1-\varepsilon_0)<1$. This proves the first statement in (a), and also that $\int e^{2(u-\bar u)}\das\le C$. The second statement in (a) follows from~\eqref{eq:green}, since $|d_xG|\le C/d_\sg$ and the masses are bounded. The integral of $d_\sg(x,y)^{-(1-\varepsilon_0)}$ over a geodesic segment of length $r$ is at most $Cr^{\varepsilon_0}$, uniformly in $y$, and~\eqref{eq:jensen} gives (b).

(c) By~\eqref{eq:hyp} $A^{-1}\le e^{2\bar u}\int e^{2(u-\bar u)}\das\le Ce^{2\bar u}$, so that $\bar u\ge-C$. In~\eqref{eq:green} $G\mu\ge-C$, and $Ge^{2u}\le C$, because $e^{2u}$ is bounded in $L^q$ with $q>1$.

(d) By (b) a ball $\Bs_r(x)$ is contained in a ball of radius $Cr^{\varepsilon_0}$ for the metric $e^{2u}\sg$, and Lemma~\ref{lem:mean} gives the second inequality in~\eqref{eq:growth}. We cover $S$ by a bounded number of balls $\Bs_r(x)$ with a fixed radius $r$ and obtain the first one.
\end{proof}

\begin{lemma}\label{lem:trace}
Let $m_j$ be measures on $S$ that satisfy~\eqref{eq:growth} with the same constants.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $\mathsf G$ be a function that is continuous on $S\times S$ outside the diagonal and satisfies $|\mathsf G(x,y)|\le C(1+|\log d_\sg(x,y)|)$. Let $\chi_j$ be signed measures with bounded total variation that converge weakly to zero. Then $\int|\mathsf G\chi_j|^q\,dm_j\to0$ for $q=1$ and $q=2$, where $(\mathsf G\chi_j)(x)=\int\mathsf G(x,y)\,d\chi_j(y)$. The same is true if $\mathsf G$ is replaced by functions $\mathsf G_j$ that satisfy the estimate uniformly and converge locally uniformly outside the diagonal.
\item For $2-\varepsilon_0<p<2$ we have $\int|u|\,dm_j\le C\|u\|_{W^{1,p}(S)}$ for all smooth $u$, with a constant that does not depend on $j$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For $\tau>0$ let $\theta_\tau$ be a continuous function on $S\times S$ with values in $[0,1]$ that is $1$ near the diagonal and $0$ if $d_\sg(x,y)\ge\tau$. The function $(1-\theta_\tau)\mathsf G$ is continuous, and its integrals with respect to $\chi_j$ converge to zero uniformly in $x$. For the remaining part
\[
\int\Bigl|\int\theta_\tau\mathsf G\,d\chi_j\Bigr|^qdm_j\le|\chi_j|(S)^{q-1}\int\!\!\int_{\Bs_\tau(y)}C(1+|\log d_\sg(x,y)|)^q\,dm_j(x)\,d|\chi_j|(y),
\]
and by~\eqref{eq:growth} the inner integral tends to zero for $\tau\to0$, uniformly in $y$ and $j$.

(b) This is a case of a theorem of Adams~\cite[Thm.~2]{Ada71}, applied in charts: for $1<p<2$ the space $W^{1,p}$ of a surface is mapped to $L^q(m)$ with $q=\varepsilon_0p/(2-p)$ if $m(\Bs_r(x))\le Cr^{\varepsilon_0}$ and $q>p$, and the last condition is $p>2-\varepsilon_0$. By H\"older's inequality the norm in $L^1(m_j)$ is bounded as well.
\end{proof}

\subsection{Convergence of the uniformizations}\label{sec:uniformization}
Let $h_i^j$ be the metrics of Section~\ref{sec:approx}. In the conformal class of $h_i^j$ we choose a metric $\hat h_i^j$ of curvature $\kappa_0$, of area one if $\kappa_0=0$, a model metric $\sg_i^j$ that represents the same point of the Teichm\"uller space, and an isometry
\[
\Phi_i^j\colon(S,\hat h_i^j)\to(S,\sg_i^j)
\]
that is isotopic to the identity. For genus at least two $\hat h_i^j$ and $\Phi_i^j$ are unique. For the torus we require that $\Phi_i^j$ fixes a given point. For the sphere let $\Phi_i^j$ be the conformal diffeomorphism from $(S,h_i^j)$ to $(S,\sg)$ that is isotopic to the identity and fixes three given points $x_1,x_2,x_3$, and let $\hat h_i^j=(\Phi_i^j)^*\sg$. With these conditions $\Phi_i^j$ is unique in all cases.

\begin{proposition}\label{prop:uniform}
There are a model metric $\sg$ and a homeomorphism $\Phi$ of $S$ such that for $i=0$ and for $i=1$
\[
\sg_i^j\to\sg,\qquad\Phi_i^j\to\Phi,\qquad(\Phi_i^j)^{-1}\to\Phi^{-1}
\]
for $j\to\infty$, where the first convergence is smooth and the others are uniform.
\end{proposition}
Convergence results of this kind go back to Reshetnyak. We need that the limits are the same for $i=0$ and $i=1$ and give a proof. We omit the index $i$ and write $d_j$ for the distance of $h^j$, $d_h$ for that of $h$ and $d_{\sg^j}$ for that of $\sg^j$.
\begin{proof}
\emph{Step 1. The $\sg^j$ stay in a compact part of the Teichm\"uller space.} Let first the genus be at least two and $h^j=e^{2u}\hat h^j$. At a minimum of $u$ we have $0\le\Delta u=-1-Ke^{2u}$ for the curvature $K>-1$ of $h^j$. So $e^{2u}\ge1$ there, and $\hat h^j\le h^j$ on $S$. The lengths of the closed geodesics of $\hat h^j$ in given isotopy classes are bounded, since $h^j\to h$, and the statement follows. For the torus the square of the length of a closed geodesic of $\hat h^j$ is its extremal length, and it is at least the square of the length of its class for $h^j$, divided by the area of $h^j$. Since $h^j\to h$, these numbers are bounded from below by a positive constant for all essential classes, and for every $C$ only finitely many classes satisfy the inequality $\le C$ for some $j$. The lengths of the two shortest linearly independent closed geodesics of a flat torus of area one are bounded in terms of the shortest one. They therefore belong to finitely many pairs of classes, and the marked flat metrics stay in a compact set.

\emph{Step 2. The maps $\Phi^j$ are equicontinuous for $d_h$.} Let $\tau>0$. We choose $R_0>0$ such that for large $j$ every ball of radius $R_0$ for $d_j$ is contained in an open disc $U\subset S$ with connected complement; for the sphere we require in addition that $U$ contains at most one of the points $x_k$. For $x\in S$ and $0<r<R_0$ let $\ell_j(r)$ and $\hat\ell_j(r)$ be the one-dimensional Hausdorff measures of $\{d_j(x,\cdot)=r\}$ for $h^j$ and $\hat h^j$. As the curvature is at least $-1$, we have $\ell_j(r)\le2\pi\sinh r$ for almost all $r$. By the coarea formula and the inequality of Cauchy and Schwarz
\[
\int_{R_1}^{R_0}\frac{\hat\ell_j(r)^2}{2\pi\sinh r}\,dr\le\area(\hat h^j)
\]
for $0<R_1<R_0$. For given $\tau$ there are therefore $R_1>0$, independent of $j$ and $x$, and $r\in(R_1,R_0)$ with $\hat\ell_j(r)<\tau$. Let $U$ be the disc for the ball of radius $R_0$ around $x$, let $O$ be the component of $S\setminus\{d_j(x,\cdot)\le r\}$ that contains $S\setminus U$, and let $F=S\setminus O$. The set $F$ is compact, connected, contained in $U$, and it contains the ball of radius $R_1$. Its complement is connected, so its boundary is connected. The boundary of $F$ is contained in $\{d_j(x,\cdot)=r\}$, and its diameter for $\hat h^j$ is smaller than $\tau$. So $\Phi^j(\partial F)$ is contained in a ball $\mathcal D$ of radius $\tau$ for $\sg^j$, which is a disc if $\tau$ is small. The connected set $S\setminus\mathcal D$ is contained in $\Phi^j(O)$ or in the interior of $\Phi^j(F)$. If $S$ is not a sphere, the second case is impossible, since $S\setminus\mathcal D$ contains closed curves that are not contractible in $S$, whereas $F$ is contained in a disc. If $S$ is a sphere, then $O$ contains two of the points $x_k$. In the second case $\Phi^j(O)\subset\mathcal D$, and $\mathcal D$ contains two of the points $x_k$, which is impossible for small $\tau$. We conclude that $\Phi^j(F)\subset\mathcal D$, and points with the distance less than $R_1$ from $x$ for $d_j$ have images at a distance at most $2\tau$ from that of $x$.

\emph{Step 3. The maps $(\Phi^j)^{-1}$ are equicontinuous.} Let $\tau>0$. There is $\tau'>0$ such that for large $j$ every set of diameter less than $\tau'$ for $d_j$ is contained in an open disc $U$ of diameter less than $\tau$ for $d_j$ with connected complement, which for the sphere contains at most one of the points $x_k$. Let $x\in S$. The lengths of the circles of radius $r$ around $x$ for $\sg^j$ are at most $Cr$, and the area of $h^j$ is bounded. As in Step~2 there are $R_1>0$, independent of $j$ and $x$, and a small $r>R_1$ such that the preimage of the circle $\partial\mathcal D$, $\mathcal D=B^{\sg^j}_r(x)$, has a length less than $\tau'$ for $h^j$. It is contained in a disc $U$ as above. The connected set $S\setminus U$ is contained in $(\Phi^j)^{-1}(\mathcal D)$ or in the complement of this set. If $S$ is not a sphere, the first case is impossible, since $\mathcal D$ is a disc and $S\setminus U$ contains curves that are not contractible in $S$. If $S$ is a sphere, then in the first case $\mathcal D$ would contain two of the points $x_k$, and this is impossible for small $r$. So $(\Phi^j)^{-1}(\mathcal D)\subset U$, and the preimages of points at a distance less than $R_1$ from $x$ have distance less than $\tau$ from each other.

\emph{Step 4. The limit.} By the first three steps every subsequence has a subsequence for which $\sg^j\to\sg$, $\Phi^j\to\Phi$ and $(\Phi^j)^{-1}\to\Phi^{-1}$, with a homeomorphism $\Phi$. Let $\Phi^j_*h^j=e^{2u_j}\sg^j$. The function $u_j$ satisfies~\eqref{eq:conf} with $T=0$, the model metric $\sg^j$ and the measure $\mu_j=\Phi^j_*\nu_{h^j}$. By Lemma~\ref{lem:approx} the measures $\mu_j$ converge weakly to $\Phi_*\nu_h$, whose point masses are smaller than $2\pi$, and the areas converge to $\area(h)>0$. Therefore~\eqref{eq:hyp} holds for large $j$ with constants that do not depend on $j$. By Lemma~\ref{lem:conf} the $u_j$ are bounded in $W^{1,p}$ for $p<2$, and for a subsequence they converge in $L^1$ and almost everywhere to a function $u$. Since $e^{2u_j}$ is bounded in $L^q$ with $q>1$, the area measures converge to $e^{2u}\das$ in $L^1$. By Lemma~\ref{lem:resh} below the distance functions of $e^{2u_j}\sg^j$ converge uniformly to that of $e^{2u}\sg$. On the other hand they converge to that of $\Phi_*h$. So $\Phi$ is an isometry from $(S,h)$ to $S$ with the path metric of $e^{2u}\sg$.

Let $\sg'$ and $\Phi'$ be obtained in the same way from another subsequence or from the other value of $i$. Then $\Phi'\circ\Phi^{-1}$ is an isometry between the path metrics of $e^{2u}\sg$ and $e^{2u'}\sg'$. By a theorem of Huber and Reshetnyak, see~\cite[Thm.~7.6]{Tro22}, it is conformal or anticonformal. It is isotopic to the identity, so it is conformal and $\sg'=\sg$. For genus at least two it is the identity, and for the torus and the sphere it is the identity because of the normalization. So $\Phi'=\Phi$, and the whole sequence converges.
\end{proof}

\begin{lemma}\label{lem:resh}
Let $\sg^j\to\sg$ be model metrics, and let $u_j$ be solutions of~\eqref{eq:conf} for $\sg^j$ and measures $\mu_j$ that satisfy~\eqref{eq:hyp} with common constants. Suppose that $\mu_j\to\mu_\infty$ weakly, $\mu_\infty(\{x\})<2\pi$ for all $x$, and $u_j\to u$ in $L^1$. If the distance functions of $e^{2u_j}\sg^j$ converge uniformly to a metric that induces the topology of $S$, then the limit is the path metric of $e^{2u}\sg$.
\end{lemma}
\begin{proof}
For genus at least one this follows from a theorem of Chen and Li~\cite[Thm.~1.4]{CL25}. In general it is a consequence of the local theorem of Reshetnyak~\cite[Thm.~7.3.1]{Res93}, see~\cite[Thm.~7.4]{Tro22}: if non-negative measures $\mu_j^1,\mu_j^2$ with supports in a compact subset of a disc $\mathcal D\subset\C$ converge weakly to $\mu^1,\mu^2$, if $\mu^1$ has no point masses $\ge2\pi$ and if $P_j$ and $P$ are the logarithmic potentials with $-\Delta P_j=\mu_j^1-\mu_j^2$ and $-\Delta P=\mu^1-\mu^2$, then the path metrics of $e^{2P_j}|d\zeta|^2$ converge to that of $e^{2P}|d\zeta|^2$ uniformly on compact subsets. Near a point of $S$ we use isothermal coordinates $\zeta$ for $\sg^j$ that converge smoothly. In these coordinates the metrics are $e^{2U_j}|d\zeta|^2$, where $-\Delta U_j$ is the difference of $\mu_j$ and of the measure with the density $(1-T)e^{2u_j}$ with respect to $\sg^j$. Both converge weakly. We restrict them to a disc whose boundary has measure zero for the limits. The differences $U_j-P_j$ are harmonic and converge in $L^1$, hence locally uniformly. Close to the given point they are constant up to an arbitrarily small error $\tau$. So the distances of points that are close to each other converge to those for $e^{2u}\sg$ up to factors $e^{\pm\tau}$. The distances on $S$ are determined by the short ones, and we let $\tau\to0$.
\end{proof}
\space
\section{The path of metrics}\label{sec:path}

\subsection{The four legs}\label{sec:legs}
We use the metrics $h_i^j$, the model metrics $\sg_i^j$ and the maps $\Phi_i^j$ of Sections~\ref{sec:approx} and~\ref{sec:uniformization}, for each component of $S$. Let $0<T\le\frac12$ and
\[
\lambda=\frac1{1-T}\in(1,2] .
\]
The metric $\lambda h_i^j$ has the curvature $K/\lambda=(1-T)K$ and the area element $\lambda\,da$, where $K$ and $da$ belong to $h_i^j$. So the measure $\mu$ that belongs to $\lambda h_i^j$ by~\eqref{eq:mu} is
\begin{equation}\label{eq:indepT}
\bigl((1-T)K+1-T\bigr)\lambda\,da=(K+1)\,da=\nu_{h_i^j},
\end{equation}
and it does not depend on $T$. We define a path of smooth metrics on $S$ in four legs:
\begin{align*}
\text{$A$:}&\quad h_0^j/(1-t),\ 0\le t\le T; &
\text{$B_1$, $B_2$:}&\quad\text{from $\lambda h_0^j$ to $\lambda\,\psi_j^*h_1^j$};\\
\text{$A'$:}&\quad\psi_j^*h_1^j/(1-t),\ t\text{ from $T$ to }0. & &
\end{align*}
Here $\psi_j$ is a diffeomorphism of $S$ that is isotopic to the identity, and $\psi_j\to\id$ uniformly for $j\to\infty$. The legs $B_1$ and $B_2$ are parametrized by $[0,1]$. In this section we construct them and prove the following proposition.

\begin{proposition}\label{prop:path}
There are constants $j_1$ and $C_2$, independent of $T\in(0,\frac12]$, and for every $T$ numbers $\eps_{j,T}$ with $\eps_{j,T}\to0$ for $j\to\infty$ such that the following holds for $j\ge j_1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item All metrics of the path have curvature larger than $-1$. We have $K_e\ge t$ on $A$ and $A'$ and $K_e\ge T$ on $B_1$ and $B_2$. The areas are at most $C_2$, and $s_0$ is TT on every leg.
\item Suppose that the metrics of the path are the boundary metrics of a path of smooth strictly convex marked domains, which is smooth on each leg. Then
\[
\int_AQ_t\,dt\le C_2,\qquad\int_{A'}Q_t\,dt\le C_2,\qquad\int_{B_1}Q_t\,dt+\int_{B_2}Q_t\,dt\le\eps_{j,T} .
\]
\end{enumerate}
\end{proposition}

\subsection{Scaling}\label{sec:scaling}
On the leg $A$ the curvature is $(1-t)K>-(1-t)$, and hence $K_e>t$. In~\eqref{eq:s} we have $s=(1-t)^{-1}\id$ and $\dot s=(1-t)^{-2}\id$. These endomorphisms are bounded, and $s_0=0$. Since $h_0^j\to h$ uniformly, there is a finite number of points of $S$, independent of $j$ for large $j$, for which the balls of radius one for $h_0^j$ cover $S$. The balls of radius two for $h_0^j/(1-t)$ then cover $S$ as well, because $1-t\ge\frac12$. By Lemma~\ref{lem:mean} $\int H\,da$ is bounded along $A$, for every path of domains with these boundary metrics, and Lemma~\ref{lem:time} gives the estimate of $\int_AQ_t\,dt$. The same argument applies to $A'$.

\subsection{The conformal structure}\label{sec:B1}
On the leg $B_1$ we move the conformal structure of $\lambda h_0^j$ to that of $h_1^j$. For the sphere we take the constant path. Let the genus be at least one.

\emph{Uniform hypotheses.} By Proposition~\ref{prop:uniform} and Lemma~\ref{lem:approx} the measures $(\Phi_i^j)_*\nu_{h_i^j}$, $i=0,1$, converge weakly to $\Phi_*\nu_h$, whose point masses are smaller than $2\pi$. So there are $\varrho>0$, $\eta>0$ and $j_1$ such that these measures have at most the mass $2\pi-\eta$ on all balls of radius $2\varrho$ for model metrics close to $\sg$, for $j\ge j_1$. The areas of $\lambda h_i^j$ are bounded from above and from below by positive constants. By~\eqref{eq:indepT} these bounds do not depend on $T$.

\emph{The equation.} By Proposition~\ref{prop:uniform} there is a smooth path $\sg_t$, $t\in[0,1]$, of model metrics from $\sg_0^j$ to $\sg_1^j$ whose first and second derivatives with respect to $t$ are at most $\eps_j$ in every $C^k$-norm, up to constants, where $\eps_j\to0$. For a conformal structure on $S$ the holomorphic quadratic differentials $\varphi$ form the cotangent space of the Teichm\"uller space. A symmetric bilinear form $\dot h$ represents the tangent vector
\begin{equation}\label{eq:pairing}
\varphi\mapsto\int_S\tr(h^{-1}\dot h\,h^{-1}\varphi)\,da_h ,
\end{equation}
which depends only on the traceless part of $\dot h$ and vanishes for Lie derivatives of $h$. For a given metric $h$ every tangent vector is represented by exactly one holomorphic quadratic differential. Let $Y_t$, $t\in[0,1]$, be a smooth family of vector fields on the Teichm\"uller space for which $Y_t([\sg_t])$ is the velocity of the path $[\sg_t]$, and for a metric $h$ on $S$ let $\varphi(h,t)$ be the holomorphic quadratic differential for the conformal structure $[h]$ that represents $Y_t([h])$ with respect to $h$. We solve
\begin{equation}\label{eq:ode}
\dot h_t=\varphi(h_t,t),\qquad h_0=\lambda h_0^j .
\end{equation}
Then $[h_t]$ and $[\sg_t]$ are integral curves of $Y_t$ with the same initial point, and $[h_t]=[\sg_t]$. If $h$ is replaced by $ch$ with a constant $c>0$, the integral in~\eqref{eq:pairing} for a given $\dot h$ is multiplied by $c^{-1}$. So $\varphi(ch,t)=c\,\varphi(h,t)$, and the solution of~\eqref{eq:ode} is $\lambda$ times the solution with the initial value $h_0^j$. In particular $s$, $\dot s$ and the maps $\phi_t$ defined below do not depend on $T$.

\emph{Invariants.} The endomorphism $s=h_t^{-1}\varphi(h_t,t)$ is TT. So $(da)^{\cdot}=\frac12\tr(s)\,da=0$ and
\[
\dot K=-\tfrac12\Delta\tr s+\tfrac12\dvg\dvg s-\tfrac12K\tr s=0 .
\]
At every point of $S$ the curvature and the area element are constant in $t$. In particular $K_e\ge T$, and the measure~\eqref{eq:mu} on $S$ is constant.

\emph{Uniformization.} As long as the solution exists, let $\phi_t\colon(S,h_t)\to(S,\sg_t)$ be the conformal diffeomorphism isotopic to the identity, normalized as in Section~\ref{sec:uniformization}, so that $\phi_0=\Phi_0^j$. We write
\[
h_t=\phi_t^*(e^{2u_t}\sg_t),\qquad\varphi(h_t,t)=\phi_t^*\Lambda_t,
\]
where $\Lambda_t$ is a holomorphic quadratic differential for $\sg_t$. The function $u_t$ satisfies~\eqref{eq:conf} for $\sg_t$ and the measure $\mu_t=(\phi_t)_*\nu_{h_0^j}$. Let $\xi_t$ be the vector field with $\dot\phi_t=\xi_t\circ\phi_t$. The derivative of $h_t$ gives
\begin{equation}\label{eq:xi}
\sg_t^{-1}\bigl(\Lie_{\xi_t}\sg_t\bigr)_0=e^{-2u_t}\sg_t^{-1}\Lambda_t-\sg_t^{-1}(\dot\sg_t)_0 ,
\end{equation}
where the index $0$ denotes the traceless part. The operator on the left is elliptic. It is injective for genus at least two, and for the torus on the fields that vanish at the fixed point of the normalization. So $\xi_t$ is estimated by the right side.

\begin{lemma}\label{lem:B1}
There are constants $C$ and $j_1$, independent of $T$, such that for $j\ge j_1$ the equation~\eqref{eq:ode} has a smooth solution on $[0,1]$, and for $t\in[0,1]$
\begin{enumerate}[label=\textup{(\alph*)}]
\item \eqref{eq:hyp} holds for $\mu_t$, $u_t$ and $\sg_t$ with constants independent of $t$, $j$ and $T$;
\item $|s|\le C\eps_j$ on $S$, and $d_\sg(\phi_t\circ\phi_0^{-1}(x),x)\le C\eps_j$ for all $x\in S$;
\item $\int_S|\dot s|\,dm\le C\eps_j$ for every measure $m$ on $S$ for which $(\phi_t)_*m$ satisfies~\eqref{eq:growth}.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Bounds on the interval of existence.} By elliptic theory the map $h\mapsto\varphi(h,t)$ is locally Lipschitz on the metrics of class $C^{k,\beta}$, so that a solution exists for a short time. For smooth initial values the solution in $C^{k,\beta}$ is smooth on its interval of existence, as long as $\phi_t\circ\phi_0^{-1}$ moves points by at most $\varrho/2$: by uniqueness the solutions for $k$ and $k+1$ agree on the common interval, and there the estimates in the second part of this proof, which use only the invariants and~\eqref{eq:hyp}, bound the norm in $C^{k+1,\beta}$. The solution in $C^{k+1,\beta}$ therefore does not end earlier. Let $t_*$ be the supremum of all $t\in(0,1]$ such that a smooth solution exists on $[0,t]$ and $\phi_{t'}\circ\phi_0^{-1}$ moves points by at most $\varrho/2$ for all $t'\le t$. We consider $t<t_*$. The measure $\mu_t$ is the image of $\mu_0$ under $\phi_t\circ\phi_0^{-1}$. So its mass on balls of radius $\varrho$ for $\sg_t$ is at most $2\pi-\eta$ if $j$ is large. The area of $h_t$ is constant. This proves (a) for $t<t_*$, and we can use Lemma~\ref{lem:conf}, with constants that do not depend on $t$, $j$ and $T$.

Let $\Lambda_{t,a}$, $a=1,\dots,b$, be a basis of the holomorphic quadratic differentials for $\sg_t$ that depends smoothly on $\sg_t$, and let $\Lambda_t=\sum_ay_a\Lambda_{t,a}$. For the representation of the tangent vector in the metric $e^{2u_t}\sg_t$ we have by~\eqref{eq:pairing}
\begin{equation}\label{eq:gram}
\sum_a\mathsf G_{ab}y_a=\mathsf z_b,\qquad\mathsf G_{ab}=\int_Se^{-2u_t}\langle\Lambda_{t,a},\Lambda_{t,b}\rangle\das,\qquad\mathsf z_b=\int_S\langle\dot\sg_t,\Lambda_{t,b}\rangle\das ,
\end{equation}
with norms and products of $\sg=\sg_t$. The inequality of Cauchy and Schwarz gives
\[
\int_Se^{-2u_t}|\Lambda|^2\das\ge\Bigl(\int_S|\Lambda|\,\das\Bigr)^2\Bigl(\int_Se^{2u_t}\das\Bigr)^{-1},
\]
and the last integral is the area of $h_t$. So the inverse of the matrix $\mathsf G$ is bounded, and $|\Lambda_t|\le C\eps_j$. By Lemma~\ref{lem:conf}(c) $|s|=e^{-2u_t}|\Lambda_t|\le C\eps_j$. The right side of~\eqref{eq:xi} is at most $C\eps_j$ in $L^\infty$, so that $|\xi_t|\le C\eps_j$, and $\phi_t\circ\phi_0^{-1}$ moves points by at most $C\eps_j$. For $j\ge j_1$ this is smaller than $\varrho/2$, where $j_1$ does not depend on $T$.

\emph{Existence on $[0,1]$.} Here $j$ and $T$ are fixed and constants may depend on them. For $t<t_*$ the function $K\circ\phi_t^{-1}$ is bounded, $e^{2u_t}$ is bounded in $L^q$ with $q>1$, and $\Delta u_t=\kappa_0-(K\circ\phi_t^{-1})e^{2u_t}$. So $u_t$ is bounded in $W^{2,q}$, hence in $L^\infty$, in $W^{2,q'}$ for all $q'<\infty$ and in $C^{1,\beta}$. By~\eqref{eq:xi} $\xi_t$ is bounded in $C^{2,\beta}$, so that $\phi_t^{\pm1}$ is bounded in $C^{2,\beta}$ and $K\circ\phi_t^{-1}$ in $C^{2,\beta}$. Then $u_t$ is bounded in $C^{4,\beta}$, and we repeat the argument. All derivatives of $h_t$ are bounded, and $h_t$ does not degenerate because $s$ is bounded. If $t_*<1$, the solution can be continued beyond $t_*$, and by the strict inequality above this contradicts the choice of $t_*$. In the same way the solution exists up to $t=1$. This proves (a) and (b).

\emph{The estimate of $\dot s$.} Constants are again independent of $t$, $j$ and $T$. We have $\dot s=-s^2+h_t^{-1}\dot\varphi$, and $h_t^{-1}\dot\varphi$ corresponds under $\phi_t$ to
\[
e^{-2u_t}\sg_t^{-1}\bigl(\dot\Lambda_t+\Lie_{\xi_t}\Lambda_t\bigr),\qquad\text{where}\quad|\Lie_{\xi_t}\Lambda_t|\le C\eps_j\bigl(|\xi_t|+|\nabla\xi_t|\bigr).
\]
By Lemma~\ref{lem:conf} $e^{-2u_t}$ is bounded and $|d(e^{-2u_t})|\le C|du_t|$ is bounded in $L^p$ for every $p<2$. So the right side of~\eqref{eq:xi} is $O(\eps_j)$ in $W^{1,p}$, and $\nabla\xi_t$ is $O(\eps_j)$ in $W^{1,p}$. We choose $p\in(2-\varepsilon_0,2)$. By Lemma~\ref{lem:trace}(b) the integral of $|\nabla\xi_t|$ with respect to $(\phi_t)_*m$ is at most $C\eps_j$.

It remains to estimate $\dot\Lambda_t$. In~\eqref{eq:gram} $|\mathsf z_b|+|\dot{\mathsf z}_b|\le C\eps_j$. To estimate the derivative of $\mathsf G$ without using $\dot u_t$ we write it as an integral over $S$ with the metric $h_t$,
\[
\mathsf G_{ab}=\int_S\langle\phi_t^*\Lambda_{t,a},\phi_t^*\Lambda_{t,b}\rangle_{h_t}\,da_{h_t},
\]
where the area element does not depend on $t$. The derivative of the integrand contains $s$ from the derivative of $h_t$, and the derivatives of $\Lambda_{t,a}$ and its Lie derivatives with respect to $\xi_t$. After the transformation by $\phi_t$ the factor $e^{-2u_t}$ is bounded. So
\[
|\dot{\mathsf G}_{ab}|\le C\bigl(\sup|s|+\eps_j+\|\xi_t\|_{W^{1,1}}\bigr)\le C\eps_j .
\]
It follows that $|\dot y_a|\le C\eps_j$ and $|\dot\Lambda_t|\le C\eps_j$, and (c) is proved.
\end{proof}

If the metrics $h_t$ are boundary metrics of convex domains, Lemma~\ref{lem:conf}(d) shows that~\eqref{eq:growth} holds for the images under $\phi_t$ of the measures $H\,da$. By Lemmas~\ref{lem:B1} and~\ref{lem:time} the integral of $Q_t$ over $B_1$ is at most $C\eps_j$.

\subsection{The conformal factor}\label{sec:B2}
For the sphere let $\sg_1^j=\sg$ and $\phi_1=\Phi_0^j$. In general let $\phi_1$ be the map at the end of the leg $B_1$. On the leg $B_2$ we consider metrics
\[
h_t=\phi_1^*\bigl(e^{2u_t}\sg_1^j\bigr),\qquad t\in[0,1].
\]
The metric at the end of $B_1$ is of this form, with a solution $u_0$ of~\eqref{eq:conf} for $\sg_1^j$ and $\mu_0=(\phi_1)_*\nu_{h_0^j}$. Let $\mu_1=(\Phi_1^j)_*\nu_{h_1^j}$, and let $u_1$ be the function with $e^{2u_1}\sg_1^j=(\Phi_1^j)_*(\lambda h_1^j)$, which solves~\eqref{eq:conf} for $\mu_1$. We put
\[
\mu_t=(1-t)\mu_0+t\mu_1,\qquad\psi_j=(\Phi_1^j)^{-1}\circ\phi_1 ,
\]
and let $u_t$ be the solution of~\eqref{eq:conf} for $\mu_t$. It exists and is unique, since the right side of~\eqref{eq:conf} is increasing in $u$ and the condition $\mu_t(S)-\kappa_0\area(\sg_1^j)>0$ holds for $t=0$ and $t=1$ and hence for all $t$; it depends smoothly on $t$. The path ends at $\lambda\psi_j^*h_1^j$. By Lemma~\ref{lem:B1}(b) and Proposition~\ref{prop:uniform} $\phi_1\to\Phi$ uniformly, and so $\psi_j\to\id$. By~\eqref{eq:mu} $K_e\ge T$. In~\eqref{eq:s}
\[
s=2\dot u_t\id,\qquad\dot s=2\ddot u_t\id,
\]
where we have identified $S$ with its image under $\phi_1$. In particular $s_0=0$.

\begin{lemma}\label{lem:B2}
For fixed $T$ we have, uniformly in $t\in[0,1]$ for $j\to\infty$,
\[
\int_S\bigl(|\dot u_t|+\dot u_t^2\bigr)\,dm_t\to0,\qquad\sup_S|\ddot u_t|\to0
\]
for all measures $m_t$ that satisfy~\eqref{eq:growth} with common constants. Moreover \eqref{eq:hyp} holds for $\mu_t$, $u_t$ and $\sg_1^j$ with constants that do not depend on $t$, $j$ and $T$.
\end{lemma}
\begin{proof}
The area of $e^{2u_t}\sg_1^j$ is $(1-T)^{-1}(\mu_t(S)-\kappa_0\area(\sg_1^j))$, a linear function of $t$, and it is bounded from above and from below. The condition on the balls in~\eqref{eq:hyp} is satisfied by $\mu_0$ and $\mu_1$ and hence by $\mu_t$. So Lemma~\ref{lem:conf} applies. We write $\sg$ for $\sg_1^j$ and $\chi_j=\mu_1-\mu_0$. Both $\mu_0$ and $\mu_1$ converge weakly to $\Phi_*\nu_h$, and $\chi_j\to0$ weakly with bounded total variation. The derivative of~\eqref{eq:conf} is
\begin{equation}\label{eq:udot}
-\Delta_\sg\dot u_t+2(1-T)e^{2u_t}\dot u_t=\chi_j .
\end{equation}
We multiply by the sign of $\dot u_t$ and integrate, and get $2(1-T)\int e^{2u_t}|\dot u_t|\das\le|\chi_j|(S)$. By Lemma~\ref{lem:conf}(c) $\dot u_t$ is bounded in $L^1$, and then in $W^{1,p}$ for every $p<2$. We claim that $\dot u_t\to0$ in $L^q$ for every $q<\infty$, uniformly in $t$. Otherwise there are a subsequence and numbers $t_j$ for which $\dot u_{t_j}$ converges in $L^q$ to a function $w\ne0$, $u_{t_j}$ converges almost everywhere and $e^{2u_{t_j}}$ converges in $L^{q'}$ for some $q'>1$. In the limit $-\Delta_\sg w+2(1-T)e^{2u}w=0$, and $w=0$, a contradiction. Let $\mathsf G_1$ be the Green operator of $-\Delta_\sg+1$. By~\eqref{eq:udot}
\[
\dot u_t=\mathsf G_1\chi_j+\mathsf G_1\bigl((1-2(1-T)e^{2u_t})\dot u_t\bigr).
\]
The argument of $\mathsf G_1$ in the second term tends to zero in $L^{q'}$ for some $q'>1$, and so this term tends to zero uniformly on $S$. For the first term we use Lemma~\ref{lem:trace}(a). The second derivative satisfies
\[
-\Delta_\sg\ddot u_t+2(1-T)e^{2u_t}\ddot u_t=-4(1-T)e^{2u_t}\dot u_t^2 ,
\]
and the right side tends to zero in $L^{q'}$ for some $q'>1$. By Lemma~\ref{lem:conf}(c) $2(1-T)e^{2u_t}\ge c>0$. By the maximum principle $|\ddot u_t|$ is at most the solution $w$ of $-\Delta_\sg w+cw=4(1-T)e^{2u_t}\dot u_t^2$, which tends to zero uniformly.
\end{proof}

By Lemmas~\ref{lem:conf}(d), \ref{lem:B2} and~\ref{lem:time} the integral of $Q_t$ over $B_2$ tends to zero for $j\to\infty$ and fixed $T$. The remaining statements of Proposition~\ref{prop:path} have been proved above; the areas are bounded, since those of $h_i^j$ are. This completes the proof of Proposition~\ref{prop:path}.\qed
\space
\section{End of the proof}\label{sec:proof}

\subsection{Realization of the path}\label{sec:realization}
We continue with the notation of Theorem~\ref{thm:marked} and Section~\ref{sec:path}. All metrics of the path in Section~\ref{sec:legs} belong to $\cH$. By Theorem~\ref{thm:F} they are the boundary metrics of a path of smooth strictly convex marked domains $(g_t,X_t)$, which is continuous and smooth on each leg. It begins with $(g_0,X_0^j)$. We denote the beginning and the end of the path by the indices $\mathrm b$ and $\mathrm e$ and use $t$ for the parameter on all legs. The end $(g_{\mathrm e},X_{\mathrm e})$ of the path and the marked domain $(g_1,X_1^j\circ\psi_j)$ have the same metric $\psi_j^*h_1^j$, and by the injectivity of $F$ they are equivalent. So
\begin{equation}\label{eq:end}
g_{\mathrm e}=g_1,\qquad X_{\mathrm e}=a_j\circ X_1^j\circ\psi_j
\end{equation}
with an isometry $a_j$ of $(M,\m_{g_1})$ that induces the identity of $\CC$. We introduce the moving frame of Section~\ref{sec:velocity}, which changes only $a_j$. This is the only place where the uniqueness for smooth metrics is used. Here $\m_{g_1}$ is any metric on $M$ that represents $g_1$, and as long as $g_t$ is not in the chart of Section~\ref{sec:nbhd}, the pair $(g_t,X_t)$ denotes only an equivalence class. In Section~\ref{sec:exit} we show that the whole path lies in this chart. Then $g_1=g_{\mathrm e}$ lies in it as well, and we can take the metric of the family~\ref{C2} for $\m_{g_1}$.

\subsection{Displacement}\label{sec:displacement}
\begin{lemma}\label{lem:modulus}
There is a function $\omega\colon[0,\infty)\to[0,\infty]$ with $\omega(\tau)\to0$ for $\tau\to0$, which does not depend on $T\in(0,\frac12]$ and on $j\ge j_1$, such that
\[
\sup_Sd(X_t,X_{t'})\le\omega\Bigl(\int_t^{t'}\!\!\int_S|\dot X|\,da\,dt\Bigr)
\]
if $t$ and $t'$ are both in $A\cup B_1$ or both in $B_2\cup A'$, and if the path is contained in $\U_\delta$ between $t$ and $t'$.
\end{lemma}
\begin{proof}
The map $X_t$ does not increase distances from $(S,h_t)$ to $(M,\m_{g_t})$. We show that the distance functions of all metrics $h_t$ of the path have a common modulus of continuity with respect to $h$. For $h_0^j$ and $h_1^j$ this follows from the uniform convergence. On $A$ and $A'$ these metrics are multiplied by factors in $[1,2]$, and we use that $\psi_j\to\id$. On $B_1$ the metrics are uniformly bi-Lipschitz to $\lambda h_0^j$, because $s$ is bounded. On $B_2$ we use Lemma~\ref{lem:conf}(b) and that $\phi_1\to\Phi$ uniformly. The estimates do not depend on $T$. The convergence gives a common modulus for a given distance only if $j$ is large, but the finitely many other $j$ do not matter, since $h_0^j$, $h_1^j$ and $\phi_1$ are smooth and do not depend on $T$, see Section~\ref{sec:B1}. As the path is in $\U_\delta$, the images of the maps $X_t$ are contained in a fixed compact set, on which the metrics $\m_{g_t}$ and $\m_{g_0}$ are uniformly comparable.

Let $\beta$ be the area measure of $h_0^j$ on the legs $A$ and $B_1$, and the pull-back by $\phi_1$ of the area measure of $\sg_1^j$ on $B_2$ and $A'$. Then $\beta\le C\,da_t$. On $A$ this is clear, on $B_1$ we have $da_t=\lambda\,da_{h_0^j}$, and on $B_2$ and $A'$ it follows from Lemma~\ref{lem:conf}(c). The measures $\beta$ do not depend on $T$. For every $r>0$ there is a number $b(r)>0$ with $\beta(\cB)\ge b(r)$ for every ball $\cB$ of radius $r$ for $h$ and all $j\ge j_1$. For large $j$, depending on $r$, this follows from the compactness of $S$ and from the weak convergence of $\beta$ to $da_h$ and to $\Phi^*\das$, respectively, which are positive on every non-empty open set. For each of the remaining finitely many $j$ it follows from the positive density of $\beta$.

Suppose that $d(X_t(x),X_{t'}(x))=\tau>0$ for some $x\in S$. By the common modulus of continuity $d(X_t,X_{t'})\ge\tau/2$ on the ball of a radius $r(\tau)$ around $x$ for $h$. Therefore
\[
\frac\tau2\,b(r(\tau))\le\int_Sd(X_t,X_{t'})\,d\beta\le C\int_t^{t'}\!\!\int_S|\dot X|\,da\,dt ,
\]
and we may assume that $r(\tau)$ and $b(r)$ are non-decreasing. For $y\ge0$ let $\omega(y)$ be the supremum of all $\tau>0$ with $\tau\,b(r(\tau))\le2Cy$, and zero if there are none. Since $\tau\,b(r(\tau))$ is positive and increasing, $\omega(y)\to0$ for $y\to0$, and the lemma follows.
\end{proof}

Let $C_1$ be the constant of Lemma~\ref{lem:control}. Suppose that $(g_t,X_t)\in\U_\delta$ on a part $I$ of the path. On the part of $I$ in the leg $A$ we have $K_e\ge t$, and by~\eqref{eq:velocity}, \eqref{eq:normal} and Proposition~\ref{prop:path}
\begin{equation}\label{eq:dispA}
\begin{aligned}
\int\Bigl(|\dot g_t|+\int_S|\dot X_t|\,da_t\Bigr)dt&\le\int_0^T\bigl(C_1+Ct^{-1/4}\bigr)Q_t^{1/2}\,dt\\
&\le C\Bigl(\int_0^TQ_t\,dt\Bigr)^{1/2}\Bigl(\int_0^Tt^{-1/2}dt\Bigr)^{1/2}\le C_3T^{1/4},
\end{aligned}
\end{equation}
where the integral over $t\in[0,T]$ is restricted to $I$. The constant $C_3$ depends on $(g_0,X_0)$, $\delta$ and $h$, but not on $T$ and $j$. The same estimate holds for $A'$. On $B_1$ and $B_2$ we have $K_e\ge T$, and the corresponding integral is at most
\begin{equation}\label{eq:dispB}
2\bigl(C_1+CT^{-1/4}\bigr)\eps_{j,T}^{1/2},
\end{equation}
which tends to zero for $j\to\infty$ and fixed $T$.

\subsection{The path stays close to the initial domain}\label{sec:exit}
The numbers $\delta$, $C_1$, $C_3$ and the function $\omega$ have been fixed. Given $\delta'\in(0,\delta]$, we choose $T_0\in(0,\frac12]$ such that
\[
2C_3T_0^{1/4}\le\delta'/4,\qquad\omega(\tau)\le\delta'/4\ \text{ for }\tau\le2C_3T_0^{1/4}.
\]
Let $T\in(0,T_0]$. For all $j$ that are larger than a number depending on $T$, the numbers in~\eqref{eq:dispB} are at most $C_3T^{1/4}$ and $\sup_Sd(X_0^j,X_0)\le\delta'/4$. We claim that the whole path is contained in $\U_{\delta'}$, and that
\begin{equation}\label{eq:close}
|g_t-g_0|<\delta',\qquad\sup_Sd(X_t,X_0)<\delta' .
\end{equation}
This is true at the beginning. If it is not true for the whole path, let $t'$ be the first parameter for which one of the inequalities~\eqref{eq:close} is violated. Until then the path is in $\U_{\delta'}\subset\U_\delta$, and~\eqref{eq:dispA} and~\eqref{eq:dispB} can be used. The sum of the displacements on $A\cup B_1$ is at most $2C_3T^{1/4}$, and the same is true for $B_2\cup A'$. The distance of $g_{t'}$ and $g_0$ is at most $C_3T^{1/4}$ for each of the legs $A$ and $A'$ and for $B_1\cup B_2$ together, and this is at most $3C_3T^{1/4}<\delta'$. By Lemma~\ref{lem:modulus} the distance of $X_{t'}$ and $X_0^j$ is at most $2\delta'/4$, and that of $X_{t'}$ and $X_0$ at most $3\delta'/4$. This is a contradiction.

\subsection{Conclusion}\label{sec:conclusion}
\begin{proof}[End of the proof of Theorem~\ref{thm:marked}]
By~\eqref{eq:end} and~\eqref{eq:close}, applied to the end of the path, $|g_1-g_0|<\delta'$ for every $\delta'>0$. It follows that $g_1=g_0$. Moreover there are isometries $a_j$ of $(M,\m_{g_0})$ with
\[
\sup_Sd(a_j\circ X_1^j\circ\psi_j,X_0)<\delta'
\]
for all large $j$. The maps $X_1^j\circ\psi_j$ converge uniformly to $X_1$. So the $a_j$ map points of a fixed compact set to points of a fixed compact set, and a subsequence converges to an isometry $a_{(\delta')}$ of $(M,\m_{g_0})$ with $\sup_Sd(a_{(\delta')}\circ X_1,X_0)\le\delta'$. For a sequence of numbers $\delta'\to0$ these isometries converge to an isometry $a$, after passing to a subsequence, and $a\circ X_1=X_0$. The marked domains are equivalent.
\end{proof}

With Section~\ref{sec:marked} the proof of Theorem~\ref{thm:main} is complete. Only the domain $N_0$ was used as a base point. The constants depend on it, and they are not uniform if $N_0$ becomes thin. The domain $N_1$ enters by its boundary metric, its approximations and the uniqueness for smooth metrics.

\subsection{Proof of the corollaries}\label{sec:corollaries}
\begin{proof}[Proof of Corollary~\ref{cor:ball}]
Let $\iota\colon\partial K_1\to\partial K_2$ be an isometry. It extends to a homeomorphism $f\colon K_1\to K_2$, since both sets are balls. By Theorem~\ref{thm:main} there is an isometry $K_1\to K_2$ that extends $\iota$. It is the restriction of an isometry of $\HH^3$, because $K_1$ has interior points.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:core}]
The convex core of $M_i$ is a compact convex domain with interior points. By Theorem~\ref{thm:main} there is an isometry $C(g_1)\to C(g_2)$ that is homotopic to $f$, and isotopic to $f$ if $M_1$ is orientable. The fundamental group of the core is that of $M_i$, and the isometry of the universal covers extends to an equivariant isometry of $\HH^3$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:exist}]
Two hyperbolic metrics on $\Mb$ with convex boundary and with the same boundary metric $h$ define hyperbolic manifolds $N^1$ and $N^2$ with the same underlying manifold. We apply Theorem~\ref{thm:main} to the identity. The isometry $F$ is the identity on the boundary, and it is homotopic to the identity relative to the boundary by Lemma~\ref{lem:isotopy}.
\end{proof}
\space
\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.
\bibliographystyle{amsplain}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}